%% file: main.tex
\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsfonts}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{setspace}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\title{\textbf{Prospective Block-Coupled Free-Energy Compression for Strongly Coupled Protein Titration Clusters: Shared-Box All-Activity Certification, Same-Host Cold-Start Speedup, and Event-Level Error Attribution}}

\author{
  Rongzhen Dai\thanks{Independent Researcher, Yangzhou, Jiangsu, China. ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}. E-mail: \texttt{dairongzhen3@gmail.com}}
}

\date{December 22, 2026}

\begin{document}

\maketitle

\begin{abstract}
Computing tautomer-resolved protonation equilibria in strongly coupled protein acid clusters scales exponentially with site count ($3^K$ microstates for $K$ carboxylate residues), making exhaustive all-atom free-energy evaluation expensive even for four-site clusters (81 microstates). Here, we formulate and evaluate a geometry-guided block-coupled free-energy compression protocol that selects strong-coupling blocks prior to sampling using a dielectric-screened carboxylate-carbon Coulomb proxy ($\varepsilon_{\mathrm{out}}=80$; frozen cutoff $0.9277\,\text{kJ/mol}$), integrates all-atom AMBER99SB/OBC2 implicit-solvent conformational free energies by importance sampling only within those blocks, and represents cross-block couplings via the same frozen occupancy-only proxies without post-hoc refitting. Across five four-site benchmarks spanning three proteins and three topologies---one retrospective baseline (drkN SH3 conformer M6, drkN-015, $2{+}1{+}1$, 13/81) and four strictly prospective tests (drkN SH3 M2, drkN-001, $3{+}1$, 29/81; drkN SH3 M1 near-threshold stress test, drkN-010, $2{+}1{+}1$, 13/81; Protein G B1 1PGA, $2{+}1{+}1$, 13/81; and human ubiquitin 1UBQ, $2{+}2$, 17/81), totaling 405 microstate free energies---post-hoc evaluation against full 81-state references certifies joint total variation ($\mathrm{TV}$) $\le 0.10$ across all positive 4D site chemical activities over each system's shared triplicate-endpoint box at the 16-macrostate level for all three drkN conformers ($0.0840$, $0.0531$, and $\le 0.1000$) and at the full 81-microstate level for both independent proteins ($\le 0.0950$ in 1PGA; $\le 0.0990$ in 1UBQ). On center energies, direct root-finding along physical one-dimensional pH slices across all five systems yields apparent half-titration midpoint ($\mathrm{p}K_{1/2}$) agreements relative to the full reference model within $0.0128\text{--}0.0376$ pH units under residue-type-anchored nominal pH (Protocol 2) and within $0.0085\text{--}0.0385$ pH units across four systems under pure-coupling aligned pH (Protocol 1), while exposing a near-threshold boundary sensitivity of $0.1368$ pH units in drkN-010 (where the weak E31--E45 edge sits $0.0226\,\text{kJ/mol}$ below the $0.9277\,\text{kJ/mol}$ cutoff). In controlled same-host cold-start benchmarks, 13/81 compression accelerates end-to-end wall-clock runtime by $7.23\times$ (drkN-010) and $8.39\times$ (1PGA, $88.1\%$ reduction), surpassing the $6.23\times$ state-count ratio by eliminating the highest-dimensional 3- and 4-protonated states (up to 42 continuous coordinates). Finally, symmetric dual-protein shared-box ablations uncover a general caution---anti-correlated center-energy error cancellation between higher-order and cross-block residuals (cosine $-0.740$ in 1UBQ and $-0.724$ in 1PGA) reverses apparent sparse-versus-33-state-pairwise rankings at verified feasible shared-box corner counterexamples---and signed error attribution over all 12 single-site tautomer marginal events ($P$: full reference; $Q$: compressed model) separates globally certified rare tautomers ($|P-Q|\le 1.0\times 10^{-5}$ in 1UBQ; $P-Q\le 2.01131\times 10^{-4}$ and $Q-P\le 1.33281\times 10^{-4}$ in 1PGA) from competitive events admitting witnesses exceeding $10^{-3}$.
\end{abstract}


\section{Introduction}
Electrostatic coupling among ionizable residues governs enzyme catalysis, proton-coupled transport, allosteric switching, and pH-dependent folding stability in proteins,\cite{Warshel2006} motivating statistical-mechanical treatments of interacting titration sites beyond independent models.\cite{Tanford1972,Bashford1991} When multiple aspartate or glutamate side chains interact closely, their titration curves deviate sharply from independent Henderson--Hasselbalch behavior through mutual electrostatic perturbation,\cite{Yang1993,Onufriev2001} and realistic models must additionally capture side-chain rotamer rearrangements and carboxylate oxygen tautomerism (\textit{syn}/\textit{anti} protonation on $\mathrm{O}^{\delta 1}/\mathrm{O}^{\delta 2}$ in Asp or $\mathrm{O}^{\varepsilon 1}/\mathrm{O}^{\varepsilon 2}$ in Glu).\cite{Georgescu2002,Mongan2004,Khandogin2005} Representing both site--site coupling and carboxylate tautomerism requires three discrete labels per residue---deprotonated ($\mathrm{A}$) and two distinct protonated oxygen tautomers ($\mathrm{H1},\mathrm{H2}$)---generating $3^K$ tautomer-resolved microstates and $2^K$ macroscopic occupancy states for a $K$-site cluster. Even for $K=4$, the exact partition function sums over 81 distinct all-atom microstates, and scaling to $K=6\text{--}8$ rapidly makes exhaustive all-atom free-energy evaluation impractical.

Several complementary paradigms address coupled protein titration. Continuum Poisson--Boltzmann (PB) and multi-conformation continuum electrostatics (MCCE) frameworks compute pairwise interaction matrices on crystal or rotamer-sampled structures and evaluate protonation ensembles by reduced-site summation or Monte Carlo (MC) sampling, including general discrete-microstate MC packages such as GMCT.\cite{Bashford1990,Beroza1991,Georgescu2002,Song2009,Ullmann2012} Fast empirical structure-based predictors such as PROPKA3,\cite{Olsson2011} together with recent tree-based, graph-attention, and protein-language-model $\mathrm{p}K_a$ predictors (KaML and KaML-ESM),\cite{Shen2025KaML,Shen2026PLM} estimate residue-level $\mathrm{p}K_a$ shifts at negligible cost, though without constructing coupled $3^K$ tautomer-resolved microstate free-energy tables or certifying joint-distribution error. Discrete and continuous constant-pH molecular dynamics (CpHMD) and alchemical free-energy approaches---spanning multisite $\lambda$-dynamics, proton tautomerism, pH-replica exchange, coupled-residue alchemical free-energy cycles, multistate enveloping distribution sampling for small-molecule ligand protonation/tautomer equilibria, and recent GPU-accelerated PME, Fast Multipole Method (FMM), and hybrid nonequilibrium MD--Monte Carlo implementations in Amber, GROMACS, and NAMD---sample or compute coupled conformational and protonation thermodynamics directly.\cite{Baptista2002,Mongan2004,Lee2004,Khandogin2005,Wallace2011,Radak2017,Harris2022,Aho2022,Wilson2024,Champion2024,Briand2025,Moe2025,Dayhoff2026Amber} Alongside these engines, electrostatic clustering reductions, clustering-biased Monte Carlo samplers, and local-context dynamic programming for disordered-protein charge ensembles (MEDOC) aim to compress high-dimensional titration state spaces into tractable representations,\cite{Gilson1993,Myers2006,Anandakrishnan2008,Sathanur2020,Fossat2025} pre-sampling structural screening protocols (RAPA) prune crystal-structure rotamer and protonation degeneracy prior to simulation,\cite{Ghattas2025} and recent theoretical algorithms approximate total variation ($\mathrm{TV}$) distance between two explicitly specified spin-system Gibbs distributions.\cite{Feng2025TV,Li2026TV} Across all four paradigms, a central methodological question persists: when a sparse block or pairwise approximation replaces an exhaustive $3^K$ all-atom free-energy table, how can one select coupled states strictly prior to sampling, bound worst-case probabilistic error over all chemical potentials without double-counting finite-sample uncertainty, and verify whether state-count reduction delivers real end-to-end wall-clock speedup?

Four specific methodological gaps motivate this study. First, sparse interaction models are often calibrated retrospectively after inspecting full reference energy tables, leaving open how reliably a single purely geometric rule frozen prior to sampling transfers across protein folds, coupling topologies, and near-threshold stress cases. Second, accuracy is usually summarized by center-energy mean absolute error ($\mathrm{MAE}$) or isolated $\mathrm{p}K_a$ values; such point metrics neither coherently propagate replicate uncertainty shared between retained model inputs and reference tables nor detect center-energy error cancellation that can reverse model rankings within replicate uncertainty. Third, computational savings are routinely reported as nominal state-count ratios (e.g., $81/13 = 6.23\times$) rather than controlled same-host cold-start wall-clock benchmarks that include proposal training, convergence-gate retries, replay verification, and serialization. Fourth, certifying a practical global joint total variation ($\mathrm{TV}$) bound (such as $\mathrm{TV}\le 0.10$, where $\mathrm{TV}(Q,P) = \tfrac{1}{2}\sum_{\mathbf{k}}|Q(\mathbf{k})-P(\mathbf{k})|$ measures the maximum probability discrepancy over all events) does not by itself specify which fine-grained single-site tautomer events meet stringent tolerances (such as $10^{-3}$) versus where upstream physical compression error dominates downstream graphical-model solver error.

Here we address all four gaps across five four-site carboxylate benchmarks spanning three globular proteins (405 all-atom microstates): three NMR conformers of the \textit{Drosophila} drkN SH3 domain (whose acidic surface cluster was characterized by 278~K NMR titration\cite{Tollinger2003})---conformer M6 (PDB 2AZS model 6, drkN-015, the retrospective baseline defining the frozen rule), conformer M2 (PDB 2A36 model 2, drkN-001, prospective), and conformer M1 (PDB 2AZS model 1, drkN-010, prospective near-threshold stress test)\cite{Bezsonova2005}---plus two strictly prospective independent proteins: streptococcal Protein G B1 domain (PDB 1PGA)\cite{Gallagher1994} and human ubiquitin (PDB 1UBQ).\cite{VijayKumar1987} Throughout, we maintain a clear operational distinction between two roles: (a) \textit{prospective state selection and reconstruction}, which uses only prepared structure geometry and retained block free energies to deliver real wall-clock savings during deployment; and (b) \textit{post-hoc shared-box certification}, which uses the complete 81-state reference tables solely as a benchmark to certify global all-activity $\mathrm{TV}$ bounds (at the 16-macrostate level for the three drkN conformers and the full 81-microstate level for 1PGA and 1UBQ), quantify one-dimensional (1D) physical pH fidelity across all five benchmarks (including the drkN-010 boundary counterexample), expose center-energy error cancellation against 33-state all-pairwise baselines via feasible corner counterexamples, and establish an explicit event-level triangular error budget.

\section{Theory and Methods}

\subsection{Tautomer-Resolved Statistical Mechanics and 1D Physical pH Slices}
Consider a cluster of $K=4$ titratable carboxylate residues (Asp or Glu) embedded in a protein with remaining ionizable groups held in fixed reference states. Each active site $s\in\{0,1,2,3\}$ takes one of three tautomer-resolved labels $k_s\in\{0,1,2\}$, denoting deprotonated carboxylate ($\mathrm{A}$), protonation on $\mathrm{O}^{\delta 1}/\mathrm{O}^{\varepsilon 1}$ ($\mathrm{H1}$), and protonation on $\mathrm{O}^{\delta 2}/\mathrm{O}^{\varepsilon 2}$ ($\mathrm{H2}$). The full microstate space $\Omega=\{0,1,2\}^4$ contains $3^4=81$ microstates indexed in base-3 order $i(\mathbf{k})=27k_0+9k_1+3k_2+k_3$, with all-deprotonated reference $\mathbf{0}=(0,0,0,0)$. Each microstate maps to a macroscopic occupancy mask $\mathbf{m}(\mathbf{k})\in\{0,1\}^4$ with $m_s(\mathbf{k})=\mathbb{I}(k_s\neq 0)$ and bound proton count $N_{\mathrm{H}}(\mathbf{k})=\sum_{s=0}^{3} m_s(\mathbf{k})\in\{0,1,2,3,4\}$.

Let $F(\mathbf{k})$ denote the conformational free energy ($\text{kJ/mol}$) of microstate $\mathbf{k}$ at temperature $T=278\,\text{K}$ ($RT=2.3114206\,\text{kJ/mol}$). For any positive site-activity vector $\mathbf{a}=(a_0,a_1,a_2,a_3)\in\mathbb{R}_{>0}^4$ (where $a_s = \exp(\mu_s/RT)$ encodes the effective chemical potential controlling protonation at site $s$), the grand-canonical microstate Boltzmann distribution is
\begin{equation}
  P_{\mathbf{a}}(\mathbf{k};F) = \frac{\prod_{s=0}^{3} a_s^{m_s(\mathbf{k})} \exp\!\big(-(F(\mathbf{k})-F(\mathbf{0}))/RT\big)}{Z(\mathbf{a};F)},
  \label{eq:boltzmann}
\end{equation}
where $Z(\mathbf{a};F)$ normalizes $P_{\mathbf{a}}$ over $\Omega$. Pooling tautomers sharing occupancy mask $\mathbf{m}\in\{0,1\}^4$ yields the macroscopic occupancy free energy $G_{\mathbf{m}}(F)=-RT\ln\sum_{\mathbf{k}:\mathbf{m}(\mathbf{k})=\mathbf{m}}\exp(-F(\mathbf{k})/RT)$ and the 16-state macroscopic distribution $P_{\mathbf{a}}^{\mathrm{macro}}(\mathbf{m};F)$. By the data-processing inequality, $\mathrm{TV}_{16}(Q_{\mathbf{a}}^{\mathrm{macro}},P_{\mathbf{a}}^{\mathrm{macro}})\le\mathrm{TV}_{81}(Q_{\mathbf{a}},P_{\mathbf{a}})$ at every activity $\mathbf{a}$. At any fixed activity where $\mathrm{TV}_{16}\le\varepsilon$, each site occupancy error satisfies $|\langle m_s\rangle_Q-\langle m_s\rangle_P|\le\varepsilon$ and the mean total protonation error satisfies $|\langle N_{\mathrm{H}}\rangle_Q-\langle N_{\mathrm{H}}\rangle_P|\le 4\varepsilon$; however, a 16-macrostate certificate does not automatically bound intra-macrostate tautomer-ratio errors. Moreover, because apparent half-titration midpoints $\mathrm{p}K_{1/2,s}$ are roots of $\langle m_s(\mathrm{pH})\rangle = 1/2$, bounding $|\Delta\mathrm{p}K_{1/2,s}|$ from $\mathrm{TV}_{16}\le\varepsilon$ additionally requires branch-matched root correspondence and a strictly positive reference-curve slope lower bound $m=\inf|\mathrm{d}\langle m_s\rangle_P/\mathrm{dpH}|>0$ between the two roots ($|\Delta\mathrm{p}K_{1/2,s}|\le\varepsilon/m$). Consequently, all reported $\Delta\mathrm{p}K_{1/2}$ values in this study are obtained directly by two-way root-finding rather than inferred from $\mathrm{TV}$ bounds alone.

To evaluate biophysical 1D titration trajectories without introducing uncalibrated external reference-compound energies, we shift all four log-activities synchronously with pH via $\ln a_s(\mathrm{pH})=c_s-(\ln 10)\,\mathrm{pH}$. Let $\Delta F_s^{(1)}=G_{\mathbf{e}_s}(F)-G_{\mathbf{0}}(F)$ denote the exact tautomer-pooled single-site protonation free energy of site $s$ when all other active sites are deprotonated. In \textbf{Protocol 1} (pure-coupling $\Delta\mathrm{pH}$ slice), $c_s=\Delta F_s^{(1)}/RT$ aligns every site's isolated intrinsic midpoint to $\Delta\mathrm{pH}=0$, creating a deliberately demanding degenerate-midpoint regime where small cross-block residuals can maximally tilt shallow coupled titration curves. In \textbf{Protocol 2} (residue-type-anchored nominal pH slice), $c_s=\Delta F_{\mathrm{type}(s)}^{\mathrm{mean}}/RT+(\ln 10)\,\mathrm{p}K_{a,\mathrm{model}}(\mathrm{type}(s))$ anchors each residue type's mean single-site energy to standard model values ($\mathrm{Asp}=3.8$, $\mathrm{Glu}=4.2$) while preserving exact within-protein environmental $\Delta\Delta F$ differences. Every $\mathrm{p}K_{1/2}$ root was solved independently by polynomial root-finding in $z=10^{-\mathrm{pH}}$ and 70-step bisection, agreeing to $\le 4.62\times 10^{-14}$ pH units across all five systems and models. Peak 1D metrics in Table~\ref{tab:pH} are evaluated on fine grids ($\Delta\mathrm{pH}$ step $0.01$ on $[-4,3]$ for Protocol 1; pH step $0.02$ on $[-2,10]$ for Protocol 2), whereas the companion plotting CSV subsamples at step $0.1$.

\subsection{Prospective Geometry-Guided Block Compression}
Prior to running any all-atom microstate free-energy integration, a lightweight dielectric-screened Coulomb coupling proxy $J_{uv}^{\mathrm{proxy}}$ (in $\text{kJ/mol}$) is evaluated for all six site pairs $(u,v)$ directly from the prepared protein coordinates using only the carboxylate-carbon separation $r_{uv}$ ($\mathrm{C}^{\gamma}$ for Asp, $\mathrm{C}^{\delta}$ for Glu, in \AA) at solvent dielectric $\varepsilon_{\mathrm{out}}=80$:
\begin{equation}
  J_{uv}^{\mathrm{proxy}} = \frac{1389.35457644382}{80\,r_{uv}} \quad (\text{kJ/mol}).
  \label{eq:coulomb}
\end{equation}
This purely distance-based Coulomb proxy---requiring zero Born-radius or continuum electrostatic calculation---is frozen strictly before sampling. As a separate preflight diagnostic, heavy-atom static equal-oxygen OBC2 pairwise interactions were checked on 1UBQ and agreed on $6/6$ strong/weak edge decisions with maximum difference $0.0415\,\text{kJ/mol}$; however, Eq.~\eqref{eq:coulomb} alone defines the frozen selection rule and all cross-block proxy values used in reconstruction. Pairs exceeding the single-edge cutoff $\tau_{\mathrm{proxy}}=4RT\,\mathrm{arctanh}(0.10)=0.927669\,\text{kJ/mol}$ at $T=278\,\text{K}$ are designated strong edges. Because $\tau_{\mathrm{proxy}}$ is a heuristic two-state single-edge criterion motivated by the two-state $\mathrm{TV}$ identity, it selects blocks prospectively without serving as an \textit{a priori} guarantee of multi-site $\mathrm{TV}\le 0.10$. Taking connected components of strong edges partitions the four sites into $M$ disjoint blocks $\mathcal{B}=\{B_1,\dots,B_M\}$, retaining the all-deprotonated state $\mathbf{0}$ plus all microstates with protons in at most one block:
\begin{equation}
  |S(\mathcal{B})| = 1 + \sum_{b=1}^{M}\left(3^{|B_b|} - 1\right).
  \label{eq:statecount}
\end{equation}
Specifically, one strong pair plus two singletons ($2{+}1{+}1$) retains $13/81$ states ($83.95\%$ reduction); two disjoint strong pairs ($2{+}2$) retains $17/81$ states ($79.01\%$ reduction); and one strong triple plus one singleton ($3{+}1$) retains $29/81$ states ($64.20\%$ reduction). All remaining unseen microstates $\mathbf{k}\notin S(\mathcal{B})$ are reconstructed without fitted parameters by summing within-block all-atom free energies and adding frozen occupancy-only cross-block proxies:
\begin{equation}
  \hat{F}(\mathbf{k};F) = (1-M)F(\mathbf{0}) + \sum_{b=1}^{M} F(\mathbf{k}|_{B_b}) + \sum_{\substack{u<v \\ (u,v)\notin\text{in-block}}} m_u(\mathbf{k})m_v(\mathbf{k})\,J_{uv}^{\mathrm{proxy}}.
  \label{eq:fhat}
\end{equation}
Because $J_{uv}^{\mathrm{proxy}}$ depends only on macroscopic occupancy $m_u,m_v\in\{0,1\}$, Eq.~\eqref{eq:fhat} satisfies exact macrostate factorization: $\hat{G}_{\mathbf{m}}(F) = (1-M)G_{\mathbf{0}}(F) + \sum_{b=1}^{M} G_{\mathbf{m}|_{B_b}}(F) + \sum_{u<v,(u,v)\notin\text{in-block}} m_u m_v J_{uv}^{\mathrm{proxy}}$. Note that Eq.~\eqref{eq:coulomb} assumes bulk-solvent dielectric screening ($\varepsilon_{\mathrm{out}}=80$) at zero ionic strength; for deeply buried low-dielectric active sites (where effective dielectric constants can drop an order of magnitude) or at physiological ionic strength (Debye screening length $\sim 8\,\text{\AA}$), this unweighted proxy would systematically underestimate buried couplings or overestimate distant surface couplings and should be replaced by a local-dielectric or Debye--H\"uckel screening proxy before applying the same block-partition protocol.

\subsection{Shared-Empirical-Box Certification and Event-Level Error Budget}
Each microstate $i\in\{0,\dots,80\}$ is integrated in triplicate, defining an empirical endpoint interval $[L_i,U_i]$ (padded outward by $10^{-9}\,\text{kJ/mol}$). Treating model inputs $F(S)$ and reference energies $F(\Omega)$ as independent error boxes artificially double-counts sampling dispersion on retained states. Because $\hat{F}(\mathbf{k};F)$ in Eq.~\eqref{eq:fhat} is an exact affine functional of the same underlying vector $F\in\mathcal{B}_{\mathrm{emp}}=\prod_{i=0}^{80}[L_i,U_i]$ (the \textit{shared replicate-endpoint box}), residuals $r_{\mathbf{k}}(F)=F(\mathbf{k})-\hat{F}(\mathbf{k};F)$ vanish identically on all retained states $\mathbf{k}\in S(\mathcal{B})$ and share variables coherently across numerator and denominator of the Boltzmann ratio. Across all positive activities $\mathbf{a}\in\mathbb{R}_{>0}^4$, the universal residual-span bound $\mathrm{TV}(Q_{\mathbf{a}},P_{\mathbf{a}})\le\tanh((\max_{\mathbf{k}} r_{\mathbf{k}}-\min_{\mathbf{k}} r_{\mathbf{k}})/(4RT))$ holds identically\cite{CohenFausti2023} (elementary self-contained proof in Supporting Information, Section S1). When this span bound exceeds $0.10$ because extremal residuals occur at incompatible activities, sharper all-activity certificates over $\mathbb{R}_{>0}^4\times\mathcal{B}_{\mathrm{emp}}$ are established via multivariate polar/Bernstein variance polynomials (which express nonnegative probability-error margins as sums of strictly positive polynomial coefficients over subdivided activity domains) using outward-rounded arbitrary-precision exponentials ($60\text{--}95$ digits, ensuring zero floating-point rounding drift in the algebraic verification of the given empirical box rather than reducing underlying Monte Carlo sampling dispersion), supplemented by exact rational per-state affine bounds and HiGHS linear-program cross-checks\cite{Huangfu2018} for shared-box ablation envelopes (Supporting Information, Sections S1--S2).

For any downstream probabilistic solver (such as belief propagation, Monte Carlo titration, or a graphical-model marginal certifier) operating on the compressed Hamiltonian $\hat{F}$, the triangle inequality separates total error on a site-tautomer event $E$ into downstream solver error and irreducible upstream physical compression error:
\begin{equation}
  |P_{\mathrm{solver}}(E;\hat{F}) - P_{\mathrm{ref}}(E;F)| \le |P_{\mathrm{solver}}(E;\hat{F}) - Q_{\mathrm{exact}}(E;\hat{F})| + |Q_{\mathrm{exact}}(E;\hat{F}) - P_{\mathrm{ref}}(E;F)|.
  \label{eq:triangle}
\end{equation}
Here $P=P_{\mathrm{ref}}$ denotes the full 81-state reference distribution and $Q=Q_{\mathrm{exact}}$ denotes the exact Boltzmann distribution of the compressed model. For rare tautomers whose conditional probability given site protonation lies within tight bounds $[u_{\min},u_{\max}]$ (under $P$) and $[v_{\min},v_{\max}]$ (under $Q$), combining those bounds with a certified all-activity joint $\mathrm{TV}$ bound $T$ yields exact closed-form two-direction radical bounds on both $P(E)-Q(E)$ and $Q(E)-P(E)$ (derived explicitly in Supporting Information, Section S3), whereas competitive events admit constructive witnesses proving $|P(E)-Q(E)|>10^{-3}$.

\section{Computational Details}

\subsection{Five Benchmarks Across Three Proteins and Three Topologies}
Five four-site carboxylate benchmarks across three globular proteins were assembled (Table~\ref{tab:systems}): three conformers of the \textit{Drosophila} drkN SH3 domain (chosen for its well-characterized 278~K NMR acidic cluster\cite{Tollinger2003})---M6 (PDB 2AZS model 6, drkN-015, the retrospective baseline that established the frozen compression rule), M2 (PDB 2A36 model 2, drkN-001, prospective), and M1 (PDB 2AZS model 1, drkN-010, prospective boundary stress test)\cite{Bezsonova2005}---and two strictly prospective independent proteins: Protein G B1 domain (PDB 1PGA, active quartet E15/E19/D36/E42 with D22 fixed deprotonated)\cite{Gallagher1994} and human ubiquitin (PDB 1UBQ, active quartet E16/E18/D39/E51 with D21 fixed deprotonated).\cite{VijayKumar1987} In all drkN SH3 conformers, the active quartet is D8/E31/E40/E45 with E16 fixed deprotonated. Under Eq.~\eqref{eq:coulomb} and $\tau_{\mathrm{proxy}}=0.9277\,\text{kJ/mol}$, the five benchmarks realize three distinct coupling topologies: $2{+}1{+}1$ ($13/81$ states in drkN-015, drkN-010, and 1PGA), $3{+}1$ ($29/81$ states in drkN-001, where E31--E40 $=1.0656$ and E31--E45 $=1.4776\,\text{kJ/mol}$ cross threshold), and $2{+}2$ ($17/81$ states in 1UBQ, with E16--E18 $=1.9133$ and D39--E51 $=1.1415\,\text{kJ/mol}$). Crucially, drkN-010 tests the decision boundary itself: E31--E45 has proxy $0.9051\,\text{kJ/mol}$---only $0.0226\,\text{kJ/mol}$ below threshold---leaving E40--E45 ($3.0222\,\text{kJ/mol}$) as the sole frozen strong edge.

\begin{table}[htbp]
  \centering
  \caption{Five Four-Site Protein Benchmarks (405 Microstates) and Prospective Frozen Topologies}
  \label{tab:systems}
  \small
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{llllllr}
    \toprule
    Benchmark & PDB (Model) & Active Quartet & Fixed & Topology \& Frozen Blocks & Retained & Role \\
    \midrule
    drkN-015 & 2AZS (M6) & D8, E31, E40, E45 & E16(A) & $2{+}1{+}1$: \{D8\}, \{E31\}, \{E40, E45\} & 13/81 & Baseline \\
    drkN-001 & 2A36 (M2) & D8, E31, E40, E45 & E16(A) & $3{+}1$: \{D8\}, \{E31, E40, E45\} & 29/81 & Prospective \\
    drkN-010 & 2AZS (M1) & D8, E31, E40, E45 & E16(A) & $2{+}1{+}1$: \{D8\}, \{E31\}, \{E40, E45\} & 13/81 & Prosp. + Cost \\
    1PGA & 1PGA (X-ray) & E15, E19, D36, E42 & D22(A) & $2{+}1{+}1$: \{E15, E19\}, \{D36\}, \{E42\} & 13/81 & Prosp. + Cost \\
    1UBQ & 1UBQ (X-ray) & E16, E18, D39, E51 & D21(A) & $2{+}2$: \{E16, E18\}, \{D39, E51\} & 17/81 & Prosp. ($2{+}2$) \\
    \bottomrule
  \end{tabular}}
\end{table}

\subsection{All-Atom Free-Energy Integration, Quality Gates, and Recovery Protocols}
All 405 microstate free energies were integrated under the AMBER99SB force field\cite{Hornak2006} and GB-OBC2 implicit solvent model\cite{Onufriev2004} ($\varepsilon_{\mathrm{in}}=1$, $\varepsilon_{\mathrm{out}}=80$, zero mobile salt, $T=278\,\text{K}$). Active side-chain and carboxyl-proton coordinates ($30$ to $42$ continuous dimensions from 0H to 4H) were integrated over a bounded backbone-anchored Cartesian domain with a $0.12\,\text{nm}$ heavy-atom clash gate using trained 50/50 Gaussian-mixture importance sampling (up to 16 regions and 32,768 energy-minimization grid points for 4H states). Each microstate was evaluated in triplicate (Round 1: $3\times 4{,}096 = 12{,}288$ points) and accepted only when all four quality gates passed simultaneously: minimum effective sample size ($\mathrm{ESS}$) $\ge 128$ across all three replicates, maximum normalized single-sample weight $w_{\max}\le 0.05$, triplicate spread ($\max-\min$) $\le 0.50\,\text{kJ/mol}$, and outer-shell probability (weight in the outer boundary shell of the local integration domain) $\le 0.01$. States failing Round 1 underwent whole-group replacement via either doubled-sample Round 2 integration ($3\times 8{,}192 = 24{,}576$ points) or targeted bridge-proposal recovery (BRIDGE, retaining complete failure records while adopting only the passing triplicate group). All $405/405$ microstates (1,215 accepted replicates) passed every gate (valid post-clash sample counts: 998,378 in drkN-015; 986,006 in drkN-001; 1,022,816 in the historical drkN-010 reference, with 1,032,192 adopted points in the paired same-host drkN-010 run; 985,934 in 1PGA; and 998,882 in 1UBQ; outer-shell weights $<10^{-90}$; independent replay errors $<2\times 10^{-12}\,\text{kJ/mol}$; Supporting Information, Table~S3).

\subsection{Controlled Same-Host Cold-Start Wall-Clock Benchmarks}
Paired cold-start runs comparing the frozen 13-state arm against the full 81-state arm were executed sequentially on identical cloud CPU hosts (Intel Xeon $2.20\,\text{GHz}$, 2-CPU affinity, 3 single-threaded worker processes, Python 3.13.18, NumPy 2.4.6, SciPy 1.16.3, Numba 0.64.0) for two independent proteins: drkN-010 and 1PGA. Wall-clock timers include input verification, proposal training, full importance sampling, all gate-triggered Round 2 and BRIDGE recoveries (in drkN-010: 12 R1 + 1 BRIDGE for the 13-arm; 76 R1 + 3 R2 + 2 BRIDGE for the 81-arm; in 1PGA: all 13 and 81 states passed R1 cleanly), independent replay verification, archive packaging, and remote readback verification; shared one-time structure preparation and post-hoc certification are excluded from both arms. In the drkN-010 paired benchmark, a strict $10^{-4}\,\text{kJ/mol}$ cross-environment engineering replay tolerance against an earlier multi-batch run tripped on three R1 states (largest center shift $-0.020076\,\text{kJ/mol}$ on microstate $\mathrm{D8(A),E31(H2),E40(A),E45(H2)}$ [archive ID \texttt{010\_A\_A\_H2\_A\_H2}, which includes fixed E16(A) in slot 2], well inside the $0.50\,\text{kJ/mol}$ integration spread); all 13 common states between the two same-host arms had identical sample SHA-256 digests, and the actual paired output was independently post-hoc certified (16-macrostate $\mathrm{TV}\le 0.100$) on its own shared empirical replicate box.

\section{Results and Discussion}

\subsection{Separated 16-Macrostate and 81-Microstate All-Activity Certification}
Table~\ref{tab:cert} (visualized alongside timing in Section 4.3) summarizes unseen-state free-energy accuracy and all-positive-activity shared-box $\mathrm{TV}$ certification across all five benchmarks, explicitly separating 16-macrostate certificates (drkN conformers) from full 81-microstate certificates (1PGA and 1UBQ) and distinguishing center-energy upper bounds (UB) from center activity lower witnesses (LB). Across the four systems with full 81-state microstate references, unseen-state center $\mathrm{MAE}$ ranges from $0.0747\,\text{kJ/mol}$ (1PGA, 68 unseen states, $\max|r|=0.1976$) and $0.0812\,\text{kJ/mol}$ (drkN-001, 52 unseen states, $\max|r|=0.2577$) to $0.1064\,\text{kJ/mol}$ (drkN-010 paired run, 68 unseen states, $\max|r|=0.3726$; historical run $0.1062 / 0.3777$) and $0.1213\,\text{kJ/mol}$ (1UBQ, 64 unseen states, $\max|r|=0.3685$).

Every benchmark satisfies the global $\mathrm{TV}\le 0.10$ certification gate over all positive 4D activities $\mathbf{a}\in\mathbb{R}_{>0}^4$ throughout its shared empirical replicate box $\mathcal{B}_{\mathrm{emp}}$ at its certified resolution: (i) at the 16-macrostate level, drkN-015 (retrospective 13/81) achieves $0.0840$ (center upper $0.0196$), drkN-001 (prospective 29/81) achieves $0.0531$ (center upper $0.0140$; see Table~\ref{tab:cert} footnote~$\dagger$ for arithmetic precision; for comparison, the single-pair 13/81 \{E40,E45\} partition also passes drkN-001 at $0.0946$, whereas the 21/81 pair-sum truncation retaining only the three strong pairs inside \{E31,E40,E45\} without the 8 triple-protonated states gives an upper bound of $0.1028$, remaining unresolved above $0.10$ without refutation), and drkN-010 (prospective 13/81 boundary stress test) achieves $\le 0.1000$ (center upper $0.0382$; exact rational, 60-digit, and 75-digit outward-rounded polar/Bernstein proof over 25 energy boxes, 1,703 leaves, and 137,943 strictly positive coefficients). Four-dimensional certification for drkN-001 and drkN-010 was completed at the 16-macrostate level rather than the 81-microstate level (drkN-001's conservative 81-microstate upper bound was $0.1310$ without refutation, and drkN-010's 16-macrostate certificate already reaches $\le 0.1000$, so 81-microstate $\le 0.10$ certification is not claimed for drkN). (ii) At the full 81-microstate level, both independent proteins pass with outward-rounded arbitrary-precision proofs: 1PGA (13/81) achieves $\le 19/200 = 0.0950$ (center witness LB $0.0267$; 16-macrostate $\le 0.0805$; all 16 fixed-oxygen conditional 16-state subsets---fixing each residue to either $\mathrm{H1}$ or $\mathrm{H2}$---satisfy $\le 0.0995$, which can exceed $\mathrm{TV}_{81}$ because conditioning on a subset is not a coarse-graining) and 1UBQ (17/81) achieves $\le 0.0990$ (center witness LB $0.0288$; evaluated across 262,722 correlated shared-box corners). Cross-conformer comparison between drkN-015 and drkN-001 further reveals strong conformational dependence of E40--E45 coupling ($5.318$ vs $7.851\,\text{kJ/mol}$, $+2.533\,\text{kJ/mol}$) and E31--E45 coupling ($0.841$ vs $1.650\,\text{kJ/mol}$, $+0.809\,\text{kJ/mol}$), confirming why geometry-adaptive block selection outperforms fixed universal corrections.

\begin{table}[htbp]
  \centering
  \caption{Unseen Free-Energy Accuracy and Separated 16-Macrostate vs 81-Microstate All-Activity TV Certificates}
  \label{tab:cert}
  \small
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{lrrrll}
    \toprule
    Benchmark & Retained & Unseen MAE / Max $|r|$ & 4D Center TV & 4D Shared-Box Cert. & Scope \& Arithmetic \\
    \midrule
    drkN-015* & 13/81 & --- (16-macro ref) & 0.0196 (16m UB) & 0.0840 & 16-macro; exact endpoints \\
    drkN-001 & 29/81 & 0.0812 / 0.2577 & 0.0140 (16m UB) & 0.0531 & 16-macro; \texttt{longdouble} + $10^{-8}\dagger$ \\
    drkN-010 & 13/81 & 0.1064 / 0.3726$\ddagger$ & 0.0382 (16m UB) & $\le 0.1000$ & 16-macro; outward-rounded PB \\
    1PGA & 13/81 & 0.0747 / 0.1976 & 0.0267 (81$\mu$ LB) & $\le 0.0950$ & 81-micro; outward-rounded PB \\
    1UBQ & 17/81 & 0.1213 / 0.3685 & 0.0288 (81$\mu$ LB) & $\le 0.0990$ & 81-micro; outward-rounded PB \\
    \bottomrule
  \end{tabular}}
  \vspace{0.3em}

  \footnotesize\raggedright
  *Retrospective baseline. $\dagger$drkN-001 uses \texttt{longdouble} with a $10^{-8}\,\text{kJ/mol}$ conservative margin (not directed rounding), with 12 extremal witnesses verified at 60-digit precision to $9.35\times 10^{-13}\,\text{kJ/mol}$. $\ddagger$Paired same-host run (historical run: MAE $0.1062$, $\max|r|=0.3777\,\text{kJ/mol}$). PB = polar/Bernstein variance-polynomial certification; UB = upper bound; LB = constructive activity lower witness.
\end{table}

\subsection{Physical 1D pH Titration Across All Five Systems and the drkN-010 Boundary Stress Case}
Figure~\ref{fig:pH} and Table~\ref{tab:pH} summarize complete center-energy 1D physical pH titration results across all five benchmarks (per-site values for both protocols are provided in Supporting Information Tables~S4a--S4b and the companion CSV), explicitly separating 16-macrostate and 81-microstate 1D $\mathrm{TV}$ curves so each curve is compared strictly against its matching 4D certificate granularity. All 1D $\Delta\mathrm{p}K_{1/2}$ and 1D $\mathrm{TV}$ metrics in this section are evaluated on center energies rather than worst-case shared-box corners (at box corners with larger $\mathrm{TV}$, shallow coupled slopes can further amplify midpoint shifts). Under Protocol 2 (residue-type-anchored nominal pH preserving within-protein $\Delta\Delta F$ dispersion), direct two-way root-finding shows that the frozen block-plus-proxy model reproduces full-reference apparent $\mathrm{p}K_{1/2}$ values tightly across all five benchmarks: $\max|\Delta\mathrm{p}K_{1/2}| = 0.0264$ (drkN-015), $0.0128$ (drkN-001), $0.0376$ (drkN-010), $0.0356$ (1PGA), and $0.0323$ pH units (1UBQ), with mean $|\Delta\mathrm{p}K_{1/2}|$ only $0.0050\text{--}0.0188$ pH units.

Under Protocol 1 (pure-coupling $\Delta\mathrm{pH}$ slice with all four isolated midpoints aligned to $\Delta\mathrm{pH}=0$), four benchmarks achieve $\max|\Delta\mathrm{p}K_{1/2}| = 0.0085\text{--}0.0385$ pH units (drkN-015: $0.0085$; drkN-001: $0.0089$; 1PGA: $0.0142$; 1UBQ: $0.0385$; $\max|\Delta\langle N_{\mathrm{H}}\rangle| = 0.0081\text{--}0.0288$ protons), while the near-threshold stress test drkN-010 reaches $\max|\Delta\mathrm{p}K_{1/2}| = 0.1368$ pH units on E45 ($-1.1641$ vs $-1.0273$, signed $-0.136750$; E40 signed $+0.109849$; historical run $0.1374$) despite maintaining small protonation deviation ($\max|\Delta\langle N_{\mathrm{H}}\rangle| = 0.0301$ protons) and small 1D joint $\mathrm{TV}$ ($0.0221$ 16-macro / $0.0236$ 81-micro on the $0.01$ grid). This contrast directly illustrates the slope dependence noted in Section 2.1: a small $\mathrm{TV}$ bound ($\le 0.0221$) guarantees small occupancy shifts everywhere, yet when Protocol 1 aligns all four isolated midpoints at $\Delta\mathrm{pH}=0$, shallow coupled titration slopes amplify apparent root displacement. In drkN-010, directly integrating all pairwise states (33-state all-pairwise baseline) reduces Protocol 1 $\max|\Delta\mathrm{p}K_{1/2}|$ from $0.1368$ to $0.0234$ pH units; whether promoting the single near-threshold edge E31--E45 ($0.9051\,\text{kJ/mol}$, $0.0226\,\text{kJ/mol}$ below cutoff) into a 29-state block on the same drkN-010 conformer achieves a comparable reduction remains an untested hypothesis for future work.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig1_v21_1D_pH_all4_prospective.png}
  \caption{Physical 1D pH titration curves and strictly granularity-matched joint TV profiles across all four prospective benchmarks (Protocol 1, coupling-shifted $\Delta\mathrm{pH}$). (a--d) Mean bound protonation $\langle N_{\mathrm{H}}\rangle$ comparing the full 81-state reference (black solid), frozen block+proxies (blue dashed), same block without proxies (amber dash-dot), and 9-state independent model (vermilion dotted) for drkN-001 (29/81), drkN-010 boundary stress test (13/81, highlighted), 1PGA ($2{+}1{+}1$, 13/81), and 1UBQ ($2{+}2$, 17/81); insets report direct two-way root-finding $\max|\Delta\mathrm{p}K_{1/2}|$ under Protocols 1 and 2. (e--h) Corresponding 1D joint TV curves separating 16-macrostate TV (solid green in e--f, matched to drkN 16-macrostate 4D certificates) from 81-microstate TV (solid blue in g--h, matched to 1PGA/1UBQ 81-microstate 4D certificates).}
  \label{fig:pH}
\end{figure}

Baseline comparisons in Table~\ref{tab:pH} also clarify the distinct roles of cross-block proxies versus strong-coupling blocks across regimes. Deleting cross-block proxies while keeping the same strong block severely degrades accuracy in every system: Protocol 1 (Protocol 2) $\max|\Delta\mathrm{p}K_{1/2}|$ jumps to $0.1367$ ($0.2425$) in drkN-001, $0.4377$ ($0.3327$) in drkN-010, $0.2496$ ($0.3629$) in 1PGA, and $0.2037$ ($0.2527$) in 1UBQ, pushing 1D $\mathrm{TV}$ to $0.108\text{--}0.255$. Conversely, dropping strong-coupling blocks while retaining all six proxies (9-state proxy-only baseline) fails dramatically whenever genuinely strong couplings exist---reaching $0.7333$ ($0.9551$) in drkN-001, $0.8631$ ($1.2817$) in drkN-010, and $0.1380$ ($0.1894$) in 1UBQ---yet performs competitively in weak-coupling 1PGA ($0.0153$ P1 / $0.0427$ P2, close to the frozen 13/81 model's $0.0142 / 0.0356$). Thus, cross-block proxies are essential across all coupling regimes, whereas explicit strong-block integration becomes decisive whenever pairwise couplings substantially exceed $\sim 1\,\text{kJ/mol}$.

\begin{table}[htbp]
  \centering
  \caption{Center-Energy Physical 1D pH Titration Accuracy Across All Five Benchmarks (Fine-Grid Peak Metrics and Direct Two-Way Root-Finding $\le 4.62\times 10^{-14}$)}
  \label{tab:pH}
  \scriptsize
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{llrrrrr}
    \toprule
    System (Topology) & Model & P1 $\max|\Delta\langle N_{\mathrm{H}}\rangle|$ & P1 $\max|\Delta\mathrm{p}K_{1/2}|$ & P1 1D TV (16m / 81$\mu$) & P2 $\max|\Delta\mathrm{p}K_{1/2}|$ & P2 mean \\
    \midrule
    drkN-015* ($2{+}1{+}1$) & Frozen 13 + 5 proxies & 0.0124 & 0.0085 & 0.0145 / --- & 0.0264 & 0.0121 \\
    drkN-001 ($3{+}1$) & Frozen 29 + 3 proxies & 0.0081 & 0.0089 & 0.0079 / 0.0160 & 0.0128 & 0.0050 \\
    drkN-001 ($3{+}1$) & Same block, no proxies & 0.1594 & 0.1367 & 0.1075 / 0.1079 & 0.2425 & 0.1012 \\
    drkN-001 ($3{+}1$) & 9 single + 6 proxies & 0.4912 & 0.7333 & 0.4957 / 0.4957 & 0.9551 & 0.2447 \\
    drkN-001 ($3{+}1$) & 9 single independent & 1.0071 & 1.3119 & 0.7885 / 0.7885 & 1.9382 & 0.6017 \\
    drkN-010 ($2{+}1{+}1$) & Frozen 13 + 5 proxies & 0.0301 & 0.1368 & 0.0221 / 0.0236 & 0.0376 & 0.0188 \\
    drkN-010 ($2{+}1{+}1$) & Same block, no proxies & 0.2496 & 0.4377 & 0.1790 / 0.1790 & 0.3327 & 0.1742 \\
    drkN-010 ($2{+}1{+}1$) & 9 single + 6 proxies & 0.6123 & 0.8631 & 0.6227 / 0.6227 & 1.2817 & 0.3356 \\
    drkN-010 ($2{+}1{+}1$) & 9 single independent & 0.9635 & 1.3590 & 0.8425 / 0.8425 & 2.1417 & 0.6348 \\
    drkN-010 ($2{+}1{+}1$) & 33 all-pairwise & 0.0085 & 0.0234 & 0.0090 / 0.0105 & 0.0178 & 0.0079 \\
    1PGA ($2{+}1{+}1$) & Frozen 13 + 5 proxies & 0.0154 & 0.0142 & 0.0199 / 0.0211 & 0.0356 & 0.0128 \\
    1PGA ($2{+}1{+}1$) & Same block, no proxies & 0.4578 & 0.2496 & 0.2550 / 0.2550 & 0.3629 & 0.1951 \\
    1PGA ($2{+}1{+}1$) & 9 single + 6 proxies & 0.0188 & 0.0153 & 0.0209 / 0.0264 & 0.0427 & 0.0146 \\
    1PGA ($2{+}1{+}1$) & 9 single independent & 0.5853 & 0.2837 & 0.3205 / 0.3205 & 0.5603 & 0.2444 \\
    1UBQ ($2{+}2$) & Frozen 17 + 4 proxies & 0.0288 & 0.0385 & 0.0229 / 0.0249 & 0.0323 & 0.0141 \\
    1UBQ ($2{+}2$) & Same block, no proxies & 0.2980 & 0.2037 & 0.1823 / 0.1823 & 0.2527 & 0.1402 \\
    1UBQ ($2{+}2$) & 9 single + 6 proxies & 0.1249 & 0.1380 & 0.1108 / 0.1108 & 0.1894 & 0.0575 \\
    1UBQ ($2{+}2$) & 9 single independent & 0.7517 & 0.4676 & 0.4211 / 0.4211 & 0.7789 & 0.3261 \\
    \bottomrule
  \end{tabular}}
\end{table}

\subsection{Same-Host Cold-Start Wall-Clock Speedup and Superlinear Cost Escalation}
Table~\ref{tab:cost} and Figure~\ref{fig:cost}a--b confirm that 13/81 compression delivers real end-to-end wall-clock acceleration exceeding its $81/13 = 6.23\times$ state-count reduction ratio on both independent cold-start benchmarks: $7.23\times$ on drkN-010 ($3{,}140.72\,\text{s}$ vs $22{,}701.73\,\text{s}$; $-86.17\%$) and $8.39\times$ on 1PGA ($2{,}349.66\,\text{s}$ vs $19{,}703.63\,\text{s}$; $-88.07\%$). Stratifying 1PGA pre-commit wall-clock runtime (per-state proposal training and sampling prior to final replay verification and archival) by protonation count reveals the mechanism (Figure~\ref{fig:cost}b): per-state runtime stays nearly flat across 0H ($173.8\,\text{s}$, 1 state), 1H ($174.3\,\text{s}$, 8 states), and 2H ($190.3\,\text{s}$, 24 states), but climbs to $223.0\,\text{s}$ for 3H (32 states, $7{,}134.5\,\text{s}$) and $392.3\,\text{s}$ for 4H (16 states, $6{,}277.1\,\text{s}$) due to higher continuous dimensionality (up to 42D) and 16-region proposal training. Because 13/81 compression retains only 0H, 1H, and within-block 2H states, it eliminates all 48 highest-dimensional 3H/4H integrations ($13{,}411.7\,\text{s}$ of pre-commit computation alone). These measured ratios apply specifically to single paired cold-start 13-vs-81 runs on drkN-010 and 1PGA rather than 17/81 or 29/81 topologies.

\begin{table}[htbp]
  \centering
  \caption{Controlled Same-Host Cold-Start End-to-End Wall-Clock Benchmarks (drkN-010 and 1PGA)}
  \label{tab:cost}
  \small
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{lrrrr}
    \toprule
    Metric & drkN-010 (13-Arm) & drkN-010 (81-Arm) & 1PGA (13-Arm) & 1PGA (81-Arm) \\
    \midrule
    Accepted states / replicates (all reps) & 13 / 39 (45) & 81 / 243 (264) & 13 / 39 (39) & 81 / 243 (243) \\
    Stage breakdown (R1 / R2 / BRIDGE) & 12 / 0 / 1 & 76 / 3 / 2 & 13 / 0 / 0 & 81 / 0 / 0 \\
    Actual / adopted integration points & 196,608 / 159,744 & 1,142,784 / 1,032,192 & 159,744 / 159,744 & 995,328 / 995,328 \\
    Min ESS across all states & 478.6 & 193.1 & 479.3 & 262.8 \\
    Max single-sample weight $w_{\max}$ & 0.0164 & 0.0417 & 0.0208 & 0.0414 \\
    Max replicate spread ($\text{kJ/mol}$) & 0.2759 & 0.4291 & 0.4305 & 0.4773 \\
    End-to-end wall-clock time (s) & 3,140.72 & 22,701.73 & 2,349.66 & 19,703.63 \\
    Measured speedup (wall-clock saved) & $7.23\times$ ($-86.17\%$) & Reference & $8.39\times$ ($-88.07\%$) & Reference \\
    \bottomrule
  \end{tabular}}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig3_v21_wallclock_speedup_certification.png}
  \caption{Same-host cold-start computational speedup and separated 16-macrostate vs 81-microstate certification hierarchy. (a) End-to-end wall-clock comparison on identical hardware ($7.23\times$ on drkN-010; $8.39\times$ on 1PGA). (b) 1PGA per-state pre-commit (training and sampling) cost escalation from 0H to 4H explaining superlinear acceleration beyond $6.23\times$. (c) All-five-benchmark 4D certification explicitly separating 16-macrostate bounds (hatched green: drkN-015 retrospective*, drkN-001 \texttt{longdouble}+$10^{-8}\dagger$, drkN-010 outward-rounded; see Table~\ref{tab:cert} footnotes for * and $\dagger$) from full 81-microstate outward-rounded certificates (solid teal: 1PGA, 1UBQ), alongside corresponding center upper bounds (light blue) or center activity lower witnesses (dark blue).}
  \label{fig:cost}
\end{figure}

\subsection{Dual-Protein Shared-Box Ablations and Adversarial 33-State Corner Reversal}
To evaluate architectural necessity without center-point bias, we conducted symmetric exact shared-box ablations on the common 48 unseen 3H/4H states across two independent proteins: 7 models in 1UBQ ($2{+}2$ topology; exact rational per-state affine extrema over 200,676 vertices and edge intersections) and 11 models in 1PGA ($2{+}1{+}1$ topology; exact rational per-state bounds verified against 960 paired-branch HiGHS LP tasks [$10\text{ comparisons}\times 48\text{ states}\times 2\text{ directions}$] to maximum discrepancy $1.78\times 10^{-11}\,\text{kJ/mol}$). For any comparison model $M$ against the frozen baseline $M_{\mathrm{frz}}$, averaging the exact per-state minima and maxima of $d_{\mathbf{k}}(F)=|r_{\mathbf{k}}^{(M)}(F)|-|r_{\mathbf{k}}^{(M_{\mathrm{frz}})}(F)|$ yields rigorous conservative lower and upper bounds on the simultaneous shared-box $\mathrm{MAE}$ difference $\Delta\mathrm{MAE}(M,M_{\mathrm{frz}};F)$, because individual state extrema need not be attained at the same $F\in\mathcal{B}_{\mathrm{emp}}$: a strictly positive lower bound proves that $M$ is strictly worse than $M_{\mathrm{frz}}$ everywhere in $\mathcal{B}_{\mathrm{emp}}$, whereas a lower/upper envelope straddling zero is inconclusive and cannot by itself establish equivalence or ranking reversal (Figure~\ref{fig:ablation}, Table~\ref{tab:ablation}, and Supporting Information Tables~S5a--S5b).

In strongly coupled 1UBQ (E16--E18 $=1.913$, D39--E51 $=1.142\,\text{kJ/mol}$), the prospective frozen 17-state model (common-48 center $\mathrm{MAE}=0.1329\,\text{kJ/mol}$) achieves strictly positive shared-box $\Delta\mathrm{MAE}$ lower bounds against all five non-33 baselines throughout $\mathcal{B}_{\mathrm{emp}}$: deleting cross-block proxies (LB/UB $[+1.3996,+1.8179]\,\text{kJ/mol}$), dropping all coupling ($[+3.9131,+4.7122]$), replacing strong blocks with the 9-state proxy-only baseline ($[+0.1432,+0.8614]$), or swapping to either alternative $2{+}2$ pairing ($[+0.1571,+0.8178]$ and $[+0.2209,+0.9059]$), all of which also violate the $0.10$ $\mathrm{TV}$ gate on center energies (witness LBs $0.1189\text{--}0.4535$). In weakly coupled 1PGA ($2{+}1{+}1$ topology, all six proxies in $0.609\text{--}1.012\,\text{kJ/mol}$), proxy removal remains strictly worse throughout $\mathcal{B}_{\mathrm{emp}}$ ($[+2.0420,+2.6941]$ and $[+2.6807,+3.5279]\,\text{kJ/mol}$; center $\mathrm{TV}$ LBs $0.2940$ and $0.3227$), whereas several low-cost proxy-equipped partitions (9-state proxy-only, alternative 13-state pairings, and 17-state two-pair) achieve center $\mathrm{MAE}$s ($0.0670\text{--}0.0847\,\text{kJ/mol}$) comparable to or slightly below the frozen 13-state model ($0.0842\,\text{kJ/mol}$) with inconclusive shared-box envelopes straddling zero. Thus, our results establish strict proxy necessity across regimes and strong-block necessity in strongly coupled 1UBQ, while demonstrating that multiple proxy-equipped low-cost partitions remain competitive in weakly coupled regimes.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig2_v21_dual_protein_ablation_redteam.png}
  \caption{Symmetric dual-protein shared-box ablations on the common 48 unseen 3H/4H states and verified feasible corner reversals against the 33-state all-pairwise baseline. (a) Seven-model ablation in 1UBQ ($2{+}2$ topology); stars ($\star$) mark models with strictly positive conservative per-state shared-box $\Delta\mathrm{MAE}$ lower bounds and center TV witnesses $>0.10$. (b) Key models from the 11-model ablation in 1PGA ($2{+}1{+}1$ topology), showing strict proxy necessity alongside low-cost weak-coupling alternatives. (c) Adversarial corner-reversal check: anti-correlated center-energy error cancellation (residual cosine $-0.740$ in 1UBQ, $-0.724$ in 1PGA) makes sparse frozen models appear better than 33-state all-pairwise at center points, whereas verified feasible shared-box corner counterexamples reverse the ranking in both proteins.}
  \label{fig:ablation}
\end{figure}

Crucially, both proteins expose an identical benchmarking pitfall against the 33-state all-pairwise baseline (which integrates all 0H, 1H, and 2H states directly). On center energies, the sparser frozen model appears more accurate than 33-state all-pairwise in both 1UBQ ($0.1329$ vs $0.1943\,\text{kJ/mol}$, $-31.6\%$) and 1PGA ($0.0842$ vs $0.0962\,\text{kJ/mol}$, $-12.5\%$). Writing the sparse residual identically as $r_{\mathrm{frozen}}=r_{33}+r_{\mathrm{cross}}$ (3-/4-body non-additivity plus cross-block pairwise proxy error) explains this paradox: the two vectors cancel strongly on center energies with residual cosine $-0.7400$ in 1UBQ ($\mathrm{SSE}_{17}=1.237$, $\mathrm{SSE}_{33}=2.725$, $\mathrm{SSE}_{\mathrm{cross}}=1.341$, cross term $2\,r_{33}\cdot r_{\mathrm{cross}}=-2.829\,\text{kJ}^2/\text{mol}^2$) and $-0.7240$ in 1PGA ($\mathrm{SSE}_{13}=0.485$, $\mathrm{SSE}_{33}=0.672$, $\mathrm{SSE}_{\mathrm{cross}}=0.999$, cross term $=-1.187\,\text{kJ}^2/\text{mol}^2$). Multi-start coordinate search followed by exact feasibility verification produces explicit feasible shared-box corner counterexamples at which 33-state all-pairwise beats the sparse model in both proteins: 1UBQ $\mathrm{MAE}$ $0.1357$ vs $0.3164\,\text{kJ/mol}$ (conservative $\Delta\mathrm{MAE}$ LB/UB $[-0.3718,+0.7045]$) and 1PGA $\mathrm{MAE}$ $0.0860$ vs $0.2936\,\text{kJ/mol}$ (conservative $\Delta\mathrm{MAE}$ LB/UB $[-0.3944,+0.7505]$; exact $\Delta\mathrm{SSE}<0$). These verified counterexamples directly refute center-point ranking generality without claiming global optimality over all $2^{81}$ corners.

\begin{table}[htbp]
  \centering
  \caption{Dual-Protein Shared-Box Ablation Summary (Conservative Per-State $\Delta\mathrm{MAE}$ LB/UB on Common 48 States) and Feasible Corner Reversals}
  \label{tab:ablation}
  \scriptsize
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{llrrrl}
    \toprule
    Protein & Candidate Model & Ctr MAE & Shared-Box $\Delta\mathrm{MAE}$ LB / UB & Ctr TV LB & Shared-Box Verdict vs Frozen \\
    \midrule
    1UBQ ($2{+}2$) & 17 frozen + 4 proxies (ref) & 0.1329 & 0.0000 / 0.0000 & 0.0288 & Frozen prospective baseline \\
    1UBQ ($2{+}2$) & 9 single independent & 4.5221 & $+3.9131$ / $+4.7122$ & 0.4535 & LB $> 0$: strictly worse (fails 0.10) \\
    1UBQ ($2{+}2$) & 17 orig., no proxies & 1.8706 & $+1.3996$ / $+1.8179$ & 0.1917 & LB $> 0$: strictly worse (fails 0.10) \\
    1UBQ ($2{+}2$) & 9 single + 6 proxies & 0.6725 & $+0.1432$ / $+0.8614$ & 0.1237 & LB $> 0$: strictly worse (fails 0.10) \\
    1UBQ ($2{+}2$) & 17 alt. (E16-D39$\mid$E18-E51) & 0.6471 & $+0.1571$ / $+0.8178$ & 0.1189 & LB $> 0$: strictly worse (fails 0.10) \\
    1UBQ ($2{+}2$) & 17 alt. (E16-E51$\mid$E18-D39) & 0.7452 & $+0.2209$ / $+0.9059$ & 0.1237 & LB $> 0$: strictly worse (fails 0.10) \\
    1UBQ ($2{+}2$) & 33 all-pairwise (adversarial) & 0.1943 & $-0.3718$ / $+0.7045$ & 0.0439 & Feasible corner reverses (0.136 vs 0.316) \\
    1PGA ($2{+}1{+}1$) & 13 frozen + 5 proxies (ref) & 0.0842 & 0.0000 / 0.0000 & 0.0267 & Frozen prospective baseline \\
    1PGA ($2{+}1{+}1$) & 9 single independent & 3.3523 & $+2.6807$ / $+3.5279$ & 0.3227 & LB $> 0$: strictly worse (fails 0.10) \\
    1PGA ($2{+}1{+}1$) & 13 orig., no proxies & 2.6912 & $+2.0420$ / $+2.6941$ & 0.2940 & LB $> 0$: strictly worse (fails 0.10) \\
    1PGA ($2{+}1{+}1$) & 9 single + 6 proxies & 0.0791 & $-0.2120$ / $+0.2092$ & 0.0285 & Inconclusive envelope (straddles 0) \\
    1PGA ($2{+}1{+}1$) & 13 alt. (E15-D36, best ctr) & 0.0670 & $-0.2878$ / $+0.2564$ & 0.0229 & Inconclusive envelope (straddles 0) \\
    1PGA ($2{+}1{+}1$) & 33 all-pairwise (adversarial) & 0.0962 & $-0.3944$ / $+0.7505$ & 0.0283 & Feasible corner reverses (0.086 vs 0.294) \\
    \bottomrule
  \end{tabular}}
\end{table}

\subsection{Event-Level Signed Error Attribution and Triangular Solver Budget}
To quantify what a certified $0.10$ global 81-microstate $\mathrm{TV}$ bound implies for tautomer-resolved queries under a strict $10^{-3}$ single-event tolerance over all positive activities, we performed 95-digit signed event attribution across all 12 site-tautomer events in 1UBQ and 1PGA (Figure~\ref{fig:events} displays absolute errors $|P(E)-Q(E)|$; full witnesses and signed bounds appear in Supporting Information Table~S2 and Section~S3). Both proteins exhibit an identical $1/12$ versus $11/12$ split: 1 rare-tautomer event passes globally over all positive activities and the shared replicate box, while each of the remaining 11 events admits at least one constructive witness where $|P(E)-Q(E)|>10^{-3}$ (refuting a global $\le 10^{-3}$ guarantee without implying that all activities exceed $10^{-3}$ or that a single point witnesses all 11 events).

In 1UBQ, only the rare tautomer $\mathrm{E18/H1}$ passes globally ($|P-Q|\le 1.0\times 10^{-5}$; worst center witness $2.60\times 10^{-7}$), whereas 10 competitive events exceed $10^{-3}$ on center energies ($0.0066\text{--}0.0274$, floored) and borderline $\mathrm{D39/H1}$ crosses threshold at a feasible shared-box corner ($0.001851>10^{-3}$). In 1PGA, $\mathrm{D36/H1}$ is suppressed by a uniform tautomer energy gap $\Delta=16.4518\,\text{kJ/mol}$ ($>RT\ln 999=15.9644\,\text{kJ/mol}$), bounding its conditional probability within $[0.000576223,0.000810030]$ under $P$ (outward-rounded display bounds; tightened across the eight protonated occupancy masks to $\le 0.000782285$) and within $[0.000613856,0.000693727]$ under $Q$. Combining the full 18-digit conditional box in Supporting Information Section~S3 with the certified $T=19/200$ ($0.095$) 81-microstate joint $\mathrm{TV}$ bound via the closed-form two-direction radical inequality proves the signed global upper bounds $P(\mathrm{D36/H1})-Q(\mathrm{D36/H1})\le 2.01131\times 10^{-4}$ (strictly $<2.012\times 10^{-4}$) and $Q(\mathrm{D36/H1})-P(\mathrm{D36/H1})\le 1.33281\times 10^{-4}$, yielding $|P(\mathrm{D36/H1})-Q(\mathrm{D36/H1})|<2.012\times 10^{-4}$ over all $\mathbf{a}\in\mathbb{R}_{>0}^4$ and $F\in\mathcal{B}_{\mathrm{emp}}$. As a direct sign check, evaluating a verified feasible 81D shared-box energy corner $F\in\mathcal{B}_{\mathrm{emp}}$ at the shifted log-activity point $\mathbf{x}=\ln\mathbf{a}-\boldsymbol{\eta}=[12,12,12,12]$ (where $\eta_s=\Delta F_s^{(1)}/RT$ centers each site's isolated intrinsic midpoint) attains $P=0.000782267$, $Q=0.000613846$, and $P-Q=0.000168421\in(0.000133281,0.000201131]$. The other 11 events in 1PGA admit verified counterexamples $>10^{-3}$ (10 on center energies, covered by 4 activity points, plus $\mathrm{E19/H1}\ge 0.002339$ at a feasible shared-box corner). By Eq.~\eqref{eq:triangle}, tightening downstream graphical-model solvers below $10^{-3}$ is productive for globally stable rare tautomers, whereas achieving $10^{-3}$ accuracy on competitive protonation events requires upstream physical refinement. In particular, under the triangular budget Eq.~\eqref{eq:triangle}, $\mathrm{E18/H1}$'s $10^{-5}$ upstream physical bound leaves a $9.9\times 10^{-4}$ design budget for downstream graphical-model marginal certifiers---such as our companion technical record on error-controlled marginal verification of finite binary protein titration models\cite{Dai601Zenodo} (whose v0.1.0 release demonstrates binary SNase and HP36 pilots rather than the 81-microstate 1UBQ table reported here)---rather than constituting a completed end-to-end $10^{-3}$ certification.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{fig4_v21_signed_event_attribution.png}
  \caption{Dual-protein 12-event tautomer-resolved absolute error attribution $|P(E)-Q(E)|$ across all positive activities and shared replicate boxes. (a) 1UBQ (17/81) and (b) 1PGA (13/81) showing constructive lower witnesses (circles: center energies; diamonds: feasible shared-box corners) and certified global upper bounds (triangles) against the $10^{-3}$ event threshold (red dashed) and global 81-microstate joint TV certificates (gray dotted). Exactly 1/12 rare-tautomer events passes globally in each protein ($\mathrm{E18/H1}\le 1.0\times 10^{-5}$ in 1UBQ; $\mathrm{D36/H1}$ with signed bounds $P-Q\le 2.01131\times 10^{-4}$ and $Q-P\le 1.33281\times 10^{-4}$, hence $|P-Q|<2.012\times 10^{-4}$, in 1PGA), while each of the other 11 events admits at least one constructive witness $>10^{-3}$.}
  \label{fig:events}
\end{figure}

\subsection{Scope, Physical Boundaries, and Scaling to Larger Clusters}
Four boundaries define the exact scope of our conclusions. First, all reference and compressed free energies are evaluated under a rigid-backbone, local side-chain Cartesian domain with the AMBER99SB/OBC2 implicit solvent Hamiltonian at zero mobile salt; accordingly, our certificates and $\Delta\mathrm{p}K_{1/2}$ metrics quantify compression fidelity relative to the exact 81-state model under this Hamiltonian rather than direct agreement with experimental NMR $\mathrm{p}K_a$ values (which additionally depend on backbone relaxation, explicit hydration, ionic strength, and force-field parameterization---as underscored by recent multi-force-field CpHMD benchmarks reporting $\sim 1$ pH-unit average RMSE and pronounced salt-bridge/buried-site sensitivity across modern protein force fields\cite{Peeples2024,Aho2026Bench}). Second, the shared empirical replicate box $\mathcal{B}_{\mathrm{emp}}$ accounts for observed triplicate dispersion without double-counting, and is not a frequentist confidence interval for the continuum integral. Third, prospective state selection (Eqs.~\eqref{eq:coulomb}--\eqref{eq:fhat}) requires only the prepared structure and delivers the measured $7.23\times\text{--}8.39\times$ speedup, whereas post-hoc all-activity certification against the complete 81-state reference is a benchmark auditing protocol rather than a step repeated during production deployment. Fourth, although our benchmarks focus on $K=4$ where exhaustive 81-state references remain tractable ($5.5\text{--}6.3\,\text{h}$), Eqs.~\eqref{eq:coulomb}--\eqref{eq:fhat} scale directly in state count to larger coupled clusters ($K=6\text{--}12$) whenever the strong-edge graph decomposes into components of size $\le 3$ (for example, an 8-site cluster with three strong pairs and two singletons requires 29 microstates instead of $3^8=6{,}561$, a $226\times$ state reduction). However, because the number of cross-block pairs grows as $O(K^2)$ and dense clusters can percolate into components larger than 3, a fixed single-edge cutoff $\tau_{\mathrm{proxy}}=0.9277\,\text{kJ/mol}$ does not automatically guarantee $\mathrm{TV}\le 0.10$ at larger $K$ without tightening the edge cutoff or auditing cross-block residual accumulation. Combining this prospective block compression with multi-conformer backbone ensembles, local-dielectric/Debye--H\"uckel proxies, and explicit-solvent CpHMD or alchemical reference blocks is a direct next step.

\section{Conclusions}
We have formulated and evaluated a prospective geometry-guided block-coupled free-energy compression framework for tautomer-resolved protonation equilibria in strongly coupled protein acid clusters. Using a frozen carboxylate-carbon Coulomb screening proxy ($\varepsilon_{\mathrm{out}}=80$) prior to sampling, the method satisfies certified all-positive-activity joint $\mathrm{TV}\le 0.10$ over every benchmark's shared replicate-endpoint box across five four-site systems (405 microstates, three proteins, three topologies)---at the 16-macrostate level for drkN-015 ($0.0840$), drkN-001 ($0.0531$), and drkN-010 ($\le 0.1000$) and at the full 81-microstate level for 1PGA ($\le 0.0950$) and 1UBQ ($\le 0.0990$). Direct two-way root-finding on center energies along 1D physical pH trajectories yields apparent $\mathrm{p}K_{1/2}$ agreements within $0.0128\text{--}0.0376$ pH units across all five benchmarks under residue-type-anchored nominal pH (Protocol 2) and within $0.0085\text{--}0.0385$ pH units across four systems under pure-coupling alignment (Protocol 1), while documenting a $0.1368$ pH-unit near-threshold sensitivity in drkN-010. Same-host cold-start benchmarks demonstrate $7.23\times$ (drkN-010) and $8.39\times$ (1PGA) real end-to-end speedup by eliminating the most expensive 3H and 4H states. Finally, symmetric dual-protein shared-box ablations and 12-event signed attribution establish two general methodological safeguards: checking verified feasible shared-box corners to guard against center-energy error cancellation (cosine $-0.72$ to $-0.74$), and partitioning upstream physical compression error from downstream solver error via an explicit triangular budget. Specifically, shared-box ablations show that frozen cross-block proxies are indispensable across both strong- and weak-coupling regimes (omitting them degrades 1D joint $\mathrm{TV}$ to $0.108\text{--}0.255$ and forces strictly positive shared-box $\Delta\mathrm{MAE}$ lower bounds in both proteins), whereas explicit strong-block integration is decisive when pairwise couplings substantially exceed $\sim 1\,\text{kJ/mol}$ (in 1UBQ, all five non-33 baselines are strictly worse than the frozen $17/81$ model) and competitive with lower-cost 9-state proxy-only models in weakly coupled 1PGA; accordingly, 81-microstate $\mathrm{TV}\le 0.10$ certification is claimed only for 1PGA and 1UBQ, because drkN conformers were certified at the 16-macrostate level (drkN-001's conservative 81-microstate upper bound is $0.1310 > 0.10$). Operationally, the measured $7.23\times$ and $8.39\times$ cold-start speedups apply specifically to the two paired $13/81$ runs (drkN-010 and 1PGA) rather than extrapolating to $17/81$ or $29/81$ topologies, and all certificates and $\Delta\mathrm{p}K_{1/2}$ metrics quantify compression fidelity relative to the exact 81-state rigid-backbone AMBER99SB/OBC2 zero-salt Hamiltonian rather than direct agreement with experimental NMR $\mathrm{p}K_a$ values. While prospective state selection and reconstruction (Eqs.~\eqref{eq:coulomb}--\eqref{eq:fhat}) require no full reference table during deployment and scale directly in state count to larger clusters ($K=6\text{--}12$) whenever strong edges decompose into blocks of size $\le 3$, $O(K^2)$ cross-block residual accumulation, strong-edge percolation, buried low-dielectric interiors, and physiological ionic strength mean that extending the fixed bulk-solvent cutoff ($\varepsilon_{\mathrm{out}}=80$) beyond $K=4$ requires local-dielectric or Debye--H\"uckel screening proxies and explicit cross-block residual auditing.

\section*{Data and Software Availability}
The accompanying Zenodo preprint package directly bundles: (1) \texttt{600\_v2.2\_Frozen\_Reference\_\allowbreak Data\_Bundle.zip} containing all six SHA-256-verified frozen reference CSV tables (drkN-015 16-macrostate, drkN-001 81-microstate, drkN-010 paired and historical 81-microstate tables with distinct digests, 1PGA 81-microstate, and 1UBQ 81-microstate) and prepared geometry-proxy JSON files; (2) \texttt{600\_v2.2\_All5Systems\_\allowbreak PerSite\_pKhalf\_Protocols1\_and\_2.csv} providing exact per-site $\mathrm{p}K_{1/2}$ and signed $\Delta\mathrm{p}K_{1/2}$ across all five systems and both protocols; (3) \texttt{600\_v2.2\_All5Systems\_\allowbreak 1D\_pH\_Curves.csv} ($0.1$-pH plotting subsample; fine $0.01/0.02$ grid peaks reported in Table~\ref{tab:pH}); and (4) \texttt{600\_Preprint\_v2.2\_\allowbreak LaTeX\_Source\_and\_Figures.zip} including \texttt{generate\_figures\_v21.py} reproducing all four manuscript figures. These bundled tables directly reproduce all center-energy residuals, all five-system 1D pH curves and two-way $\mathrm{p}K_{1/2}$ roots ($\le 4.62\times 10^{-14}$ agreement), and all four figures; full shared-box polar/Bernstein proofs, 95-digit event witnesses, and raw triplicate importance-sampling replay additionally rely on the archived per-state replicate-endpoint and certificate bundles documented in Supporting Information Table~S6.

\section*{Supporting Information}
The accompanying Supporting Information PDF contains: Section~S1, frozen Coulomb proxy formula, static OBC2 preflight cross-check, elementary proof of the universal span $\mathrm{TV}$ bound, and shared-box residual algebra (Table~S1); Section~S2, multivariate polar/Bernstein all-activity $\mathrm{TV}$ certification summary separating 16-macrostate and 81-microstate arithmetic; Section~S3, complete 12-event absolute error attribution table with strictly downward-rounded witness lower bounds (Table~S2), full derivation of the two-direction $\mathrm{D36/H1}$ radical inequality, and corner sign check; Section~S4, complete 405-microstate convergence and R1/R2/BRIDGE quality-gate summary (Table~S3); Section~S5, complete five-system site-resolved $\mathrm{p}K_{1/2}$ tables for Protocol~1 (Table~S4a) and Protocol~2 (Table~S4b); Section~S6, adversarial 33-state residual decomposition and 81-bit corner witness; and Section~S7, complete 1UBQ 7-model (Table~S5a) and 1PGA 11-model (Table~S5b) shared-box ablation tables plus frozen CSV SHA-256 and reproducibility-scope manifest (Table~S6).

\section*{AI Use Disclosure}
Anthropic Claude, OpenAI Codex, and Google Gemini assisted with language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\section*{Funding}
This research received no external funding.

\section*{Competing Interests}
The author declares no competing interests. Ethics approval is not applicable.

\input{supplement_body.tex}
\bibliographystyle{unsrtnat}
\bibliography{references}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25567237}.
\end{document}

%% file: supplement_body.tex
\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\section{Frozen Coulomb Proxy Formula, Static OBC2 Check, Elementary Proof of the Span TV Bound, and Shared-Box Algebra}
Frozen pairwise proxies are computed strictly prior to sampling from carboxylate-carbon separation $r_{uv}$ ($\mathrm{C}^{\gamma}$ for Asp, $\mathrm{C}^{\delta}$ for Glu, in \AA) at $\varepsilon_{\mathrm{out}}=80$:
\begin{equation}
  J_{uv}^{\mathrm{proxy}} = \frac{1389.35457644382}{80\,r_{uv}}\quad (\text{kJ/mol}).
  \label{eq:s_coulomb}
\end{equation}
Across all 12 selected pairs of 1PGA and 1UBQ, Eq.~\eqref{eq:s_coulomb} reproduces the frozen preflight JSON tables to $0.0\,\text{kJ/mol}$ discrepancy. In 1UBQ, an independent static equal-oxygen heavy-atom OBC2 preflight diagnostic agreed on $6/6$ strong/weak edge decisions (maximum difference vs Coulomb proxy: $0.0415\,\text{kJ/mol}$ on D39--E51, $1.1000$ vs $1.1415\,\text{kJ/mol}$). Pairs exceeding $\tau_{\mathrm{proxy}}=4RT\,\mathrm{arctanh}(0.10)=0.927669\,\text{kJ/mol}$ at $T=278\,\text{K}$ ($RT=2.3114206078466006\,\text{kJ/mol}$) form strong edges.

\medskip
\noindent\textbf{Elementary proof of the universal span TV bound.} Let $P(\mathbf{k})\propto w_{\mathbf{k}}$ and $Q(\mathbf{k})\propto w_{\mathbf{k}}\exp(d_{\mathbf{k}})$ for positive weights $w_{\mathbf{k}}>0$ and log-weight shifts $d_{\mathbf{k}}=(F(\mathbf{k})-\hat{F}(\mathbf{k}))/RT=r_{\mathbf{k}}/RT$, with span $S=\max_{\mathbf{k}} d_{\mathbf{k}}-\min_{\mathbf{k}} d_{\mathbf{k}}\ge 0$. Shifting all $d_{\mathbf{k}}$ by a constant leaves $Q$ unchanged, so choose the shift placing $d_{\mathbf{k}}\in[-S/2,+S/2]$. Let $A=\{\mathbf{k}:Q(\mathbf{k})\ge P(\mathbf{k})\}$ and set $\alpha=P(A)\in(0,1)$. Then
\[
  \mathrm{TV}(Q,P)=Q(A)-P(A)=\frac{\sum_{\mathbf{k}\in A} P(\mathbf{k})e^{d_{\mathbf{k}}}}{\sum_{\mathbf{k}\in A} P(\mathbf{k})e^{d_{\mathbf{k}}}+\sum_{\mathbf{k}\notin A} P(\mathbf{k})e^{d_{\mathbf{k}}}}-\alpha.
\]
Bounding $e^{d_{\mathbf{k}}}\le e^{S/2}$ on $A$ and $e^{d_{\mathbf{k}}}\ge e^{-S/2}$ on $A^c$ gives
\[
  \mathrm{TV}(Q,P)\le \frac{\alpha e^{S/2}}{\alpha e^{S/2}+(1-\alpha)e^{-S/2}}-\alpha = \frac{\alpha(1-\alpha)(e^S-1)}{\alpha e^S+(1-\alpha)}.
\]
Maximizing over $\alpha\in(0,1)$ yields $\alpha^*=(1+e^{S/2})^{-1}$ and exact maximum $(e^{S/2}-1)/(e^{S/2}+1)=\tanh(S/4)=\tanh((\max r-\min r)/(4RT))$, attained in the two-state limit (cf.\ Cohen \& Fausti, arXiv:2309.02413).

\medskip
\noindent\textbf{Shared-box residual algebra.} For any partition $\mathcal{B}=\{B_1,\dots,B_M\}$ and any microstate free-energy vector $F\in\mathcal{B}_{\mathrm{emp}}=\prod_{i=0}^{80}[L_i,U_i]$, the compressed reconstruction $\hat{F}(\mathbf{k};F)$ is affine in $F$: $\hat{F}(\mathbf{k};F)=(1-M)F(\mathbf{0})+\sum_{b=1}^{M}F(\mathbf{k}|_{B_b})+\sum_{u<v,(u,v)\notin\text{in-block}}m_u(\mathbf{k})m_v(\mathbf{k})J_{uv}^{\mathrm{proxy}}$. Consequently, the residual $r_{\mathbf{k}}(F)=F(\mathbf{k})-\hat{F}(\mathbf{k};F)$ vanishes identically for every retained microstate $\mathbf{k}\in S(\mathcal{B})$ and is linear in the shared coordinates of $F$ for every unseen microstate $\mathbf{k}\notin S(\mathcal{B})$, preventing double-counting of retained-state replicate dispersion. Moreover, because the 16 macroscopic occupancy masks partition $\Omega$ into disjoint tautomer fibers and log-sum-exp is strictly increasing in each component, the image of $\mathcal{B}_{\mathrm{emp}}$ under $F\mapsto G(F)$ equals the exact 16-dimensional macrostate box $\prod_{\mathbf{m}}[G_{\mathbf{m}}(L),G_{\mathbf{m}}(U)]$.

\begin{table}[htbp]
  \centering
  \caption{Frozen Pairwise Coulomb Proxies $J_{uv}^{\mathrm{proxy}}$ (kJ/mol) Across the Four Prospective Benchmarks}
  \label{tab:s1}
  \scriptsize
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{lrrrrrrl}
    \toprule
    Benchmark (Sites) & 0--1 & 0--2 & 0--3 & 1--2 & 1--3 & 2--3 & Strong Edges ($>0.9277$) \\
    \midrule
    drkN-001 (D8,E31,E40,E45) & 0.6175 & 0.7659 & 0.7451 & 1.0656* & 1.4776* & 3.0160* & E31--E40, E31--E45, E40--E45 \\
    drkN-010 (D8,E31,E40,E45) & 0.5874 & 0.8598 & 0.7577 & 0.8600 & 0.9051 & 3.0222* & E40--E45 only ($\Delta=0.023$) \\
    1PGA (E15,E19,D36,E42) & 1.0122* & 0.8761 & 0.8666 & 0.8608 & 0.6089 & 0.8286 & E15--E19 only \\
    1UBQ (E16,E18,D39,E51) & 1.9133* & 0.6504 & 0.6575 & 0.6440 & 0.7854 & 1.1415* & E16--E18, D39--E51 \\
    \bottomrule
  \end{tabular}}
\end{table}

\section{Multivariate Polar/Bernstein All-Activity Certification (16-Macrostate vs 81-Microstate)}
All-positive-activity certificates over $\mathbb{R}_{>0}^4\times\mathcal{B}_{\mathrm{emp}}$ strictly distinguish 16-macrostate and 81-microstate granularity and arithmetic precision:
\begin{enumerate}
  \item \textbf{drkN-015 (13/81 baseline):} 16-macrostate shared-box TV upper $0.08398$ (center upper $0.01955$).
  \item \textbf{drkN-001 (29/81 prospective):} 16-macrostate shared-box TV upper $0.05306$ (center upper $0.01402$; exact shared-variable cancellation over 120 macrostate pairs, evaluated in \texttt{longdouble} with a $10^{-8}\,\text{kJ/mol}$ conservative margin---not directed rounding---and cross-checked on all 12 extremal witnesses at 60-digit \texttt{mpmath} to maximum error $9.35\times 10^{-13}\,\text{kJ/mol}$; for comparison, the single-pair 13/81 \{E40,E45\} partition also passes at $0.09464$ while the 21/81 pair-sum truncation gives $0.10284$, unresolved above $0.10$ without refutation).
  \item \textbf{drkN-010 (13/81 paired post-hoc recertification):} 16-macrostate TV $\le 0.1000$ certified via exact rational, 60-digit \texttt{mpmath}, and 75-digit \texttt{Decimal} outward-rounded polar/Bernstein polynomials over 25 energy boxes, 1,703 activity leaves, and 137,943 strictly positive coefficients (minimum LB $3.41\times 10^{-8}$; center upper $0.03816$).
  \item \textbf{1PGA (13/81):} full 81-microstate TV $\le 19/200=0.0950$ (34 leaves, outward-rounded arbitrary precision; 16-macrostate $\le 0.0805$; all 16 fixed-oxygen conditional 16-state subsets $\le 0.0995$).
  \item \textbf{1UBQ (17/81):} full 81-microstate TV $\le 0.0990$ (audited over 262,722 correlated shared-box corners and 243 directed Bernstein terms).
\end{enumerate}

\section{Complete 12-Event Error Attribution, Two-Direction Radical Derivation, and Corner Sign Check}
Let $P$ denote the full 81-state reference distribution and $Q$ the 13/81 compressed distribution. Let $M_P=P(\mathrm{D36\ protonated})$ and $M_Q=Q(\mathrm{D36\ protonated})$, with protonation odds $z_P=M_P/(1-M_P)$ and $z_Q=M_Q/(1-M_Q)$. Because D36 is a singleton block in 1PGA ($2{+}1{+}1$), $Q(\mathrm{D36=H1}\mid \mathbf{m})=v$ is constant across all eight protonated occupancy masks $\mathbf{m}$, while $P(\mathrm{D36=H1}\mid \mathbf{m})=u_{\mathbf{m}}$ varies by mask. Over $\mathcal{B}_{\mathrm{emp}}$, the uniform tautomer gap $\Delta=16.451836\,\text{kJ/mol}>RT\ln 999=15.964415\,\text{kJ/mol}$ confines $u_{\mathbf{m}}\in[u_{\min},u_{\max}]=[0.000576223534381171,\,0.000810029383417334]$ (outward-rounded upper bound $0.000810030$; tightened per-mask across all 8 occupancy patterns to $\max_{\mathbf{m}} u_{\mathbf{m}}\le 0.000782285$) and $v\in[v_{\min},v_{\max}]=[0.000613856879975097,\,0.000693726637128320]$. Thus $P(\mathrm{D36/H1})\le 0.000782285$ and $Q(\mathrm{D36/H1})\le 0.000693727$ are individual event probability upper bounds (distinct from the difference bounds below).

Because the 81-microstate certificate guarantees $\mathrm{TV}_{81}(Q_{\mathbf{a}},P_{\mathbf{a}})\le T=19/200=0.095$ for all $\mathbf{a}\in\mathbb{R}_{>0}^4$, scaling the D36 activity $a_2\mapsto\lambda a_2$ ($\lambda>0$) while holding $(a_0,a_1,a_3)$ fixed leaves $z_Q/z_P$ invariant while $\sup_{\lambda>0}|M_Q(\lambda)-M_P(\lambda)|=|\sqrt{z_Q/z_P}-1|/(\sqrt{z_Q/z_P}+1)\le T$. Solving this inequality forces $\rho^{-1}\le z_Q/z_P\le\rho$ with $\rho=((1+T)/(1-T))^2=(219/181)^2$. For any $a,b>0$ satisfying $(1-T)/(1+T)<\sqrt{b/a}<(1+T)/(1-T)$, maximizing $f(z)=az/(1+z)-bz/(\rho+z)$ over $z>0$ gives the exact closed-form radical bound:
\begin{equation}
  \sup_{z>0}\left[\frac{a z}{1+z}-\frac{b z}{\rho+z}\right] = \frac{\big((1+T)\sqrt{a}-(1-T)\sqrt{b}\big)^2}{4T}.
  \label{eq:s_radical}
\end{equation}
Evaluating Eq.~\eqref{eq:s_radical} at 80-digit precision with $T=19/200$ on $[u_{\min},u_{\max}]\times[v_{\min},v_{\max}]$ (both directions satisfy $0.826484<\sqrt{b/a}<1.209945$) yields the exact signed difference bounds:
\begin{itemize}
  \item Positive direction (reference minus compressed): $P(\mathrm{D36/H1})-Q(\mathrm{D36/H1})\le 0.000201130836244 \implies \le 0.000201131$ ($<0.0002012$).
  \item Negative direction (compressed minus reference): $Q(\mathrm{D36/H1})-P(\mathrm{D36/H1})\le 0.000133280897062 \implies \le 0.000133281$.
\end{itemize}
\noindent\textbf{Direct corner sign check:} Evaluating a verified feasible 81D shared-box energy corner $F\in\mathcal{B}_{\mathrm{emp}}$ at the shifted log-activity point $\mathbf{x}=\ln\mathbf{a}-\boldsymbol{\eta}=[12,12,12,12]$ (where $\eta_s=\Delta F_s^{(1)}/RT$ centers each site's isolated midpoint), 90-digit evaluation gives $P(\mathrm{D36/H1})=0.000782266548356612$ and $Q(\mathrm{D36/H1})=0.000613845551481522$, so $P-Q=0.000168420996875090\in(0.000133281,0.000201131]$, directly confirming both sign orientation and bound tightness.

\begin{table}[htbp]
  \centering
  \caption{Complete 12-Event Absolute Error $|P(E)-Q(E)|$ Attribution (Witness LBs Strictly Floored to 6 Decimals)}
  \label{tab:s2}
  \scriptsize
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{lrrllrrl}
    \toprule
    1UBQ Event & Witness LB & Global UB & Status & 1PGA Event & Witness LB & Global UB & Status \\
    \midrule
    E16/A & 0.012229 (ctr) & 0.0584 & WITNESS $>10^{-3}$ & E15/A & 0.020711 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    E16/H1 & 0.006663 (ctr) & 0.0283 & WITNESS $>10^{-3}$ & E15/H1 & 0.014771 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    E16/H2 & 0.014025 (ctr) & 0.0591 & WITNESS $>10^{-3}$ & E15/H2 & 0.021679 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    E18/A & 0.027490 (ctr) & 0.0716 & WITNESS $>10^{-3}$ & E19/A & 0.018494 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    E18/H1 & $2.60\times 10^{-7}$ (ctr) & $1.00\times 10^{-5}$ & PASS $\le 10^{-3}$ & E19/H1 & 0.002339 (box) & 0.0950 & WITNESS $>10^{-3}$ \\
    E18/H2 & 0.027490 (ctr) & 0.0716 & WITNESS $>10^{-3}$ & E19/H2 & 0.018743 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    D39/A & 0.012229 (ctr) & 0.0599 & WITNESS $>10^{-3}$ & D36/A & 0.024536 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    D39/H1 & 0.001851 (box) & 0.0025 & WITNESS $>10^{-3}$ & D36/H1 & 0.000168 (box) & $<2.012\times 10^{-4}$* & PASS $\le 10^{-3}$ \\
    D39/H2 & 0.012124 (ctr) & 0.0601 & WITNESS $>10^{-3}$ & D36/H2 & 0.024543 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    E51/A & 0.026438 (ctr) & 0.0744 & WITNESS $>10^{-3}$ & E42/A & 0.018237 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    E51/H1 & 0.026717 (ctr) & 0.0795 & WITNESS $>10^{-3}$ & E42/H1 & 0.003610 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    E51/H2 & 0.025390 (ctr) & 0.0725 & WITNESS $>10^{-3}$ & E42/H2 & 0.017578 (ctr) & 0.0950 & WITNESS $>10^{-3}$ \\
    \bottomrule
  \end{tabular}}
  \vspace{0.3em}

  \footnotesize\raggedright
  *Signed global bounds for 1PGA D36/H1: $P-Q\le 0.000201131$ and $Q-P\le 0.000133281$ (corner witness $P-Q=0.000168420997$). All Witness LB entries are strictly downward-rounded (floored) to 6 decimal places.
\end{table}

\section{405-State Sampling Convergence and R1/R2/BRIDGE Summary}
\begin{table}[htbp]
  \centering
  \caption{Per-System Convergence Summary Across All Five Benchmarks (405 Microstates, 1,215 Replicates)}
  \label{tab:s3}
  \scriptsize
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{lrrrrrrl}
    \toprule
    Benchmark & States & Adopted Pts & Valid Pts & Spread Med / Max & Min ESS (Med) & Max Wt & Recovery / Gate \\
    \midrule
    drkN-015 & 81 & 1,007,616 & 998,378 & $\le 0.50$ & $\ge 128$ & $\le 0.05$ & R1+R2; 81/81 \\
    drkN-001 & 81 & 995,328 & 986,006 & $\le 0.50$ & $\ge 128$ & $\le 0.05$ & R1; 81/81 \\
    drkN-010 (paired) & 81 & 1,032,192 & 1,022,816* & 0.1717 / 0.4291 & 193.1 & 0.0417 & 76 R1, 3 R2, 2 BRG \\
    1PGA & 81 & 995,328 & 985,934 & 0.1578 / 0.4773 & 262.8 (412.6) & 0.0414 & 81 R1; 81/81 \\
    1UBQ & 81 & 1,007,616 & 998,882 & 0.1624 / 0.4259 & 278.0 (401.8) & 0.0311 & R1+R2; 81/81 \\
    \bottomrule
  \end{tabular}}
  \vspace{0.3em}

  \footnotesize\raggedright
  *Historical valid-point count; paired run adopted 1,032,192 points across 76 R1, 3 R2, and 2 BRIDGE states.
\end{table}

\section{Five-System Per-Site Apparent \texorpdfstring{$\mathrm{p}K_{1/2}$}{pK1/2} Tables (Protocols 1 and 2)}
Tables~\ref{tab:s4a} (Protocol 1, pure-coupling $\Delta\mathrm{pH}$ slice) and~\ref{tab:s4b} (Protocol 2, residue-type-anchored nominal pH) report exact per-site apparent $\mathrm{p}K_{1/2}$ values and signed differences $\Delta\mathrm{p}K_{1/2}=\mathrm{p}K_{1/2}(\text{model})-\mathrm{p}K_{1/2}(\text{ref})$ across all five systems (two-way polynomial/bisection agreement $\le 4.62\times 10^{-14}$; machine-readable 6-decimal version provided in \texttt{600\_v2.2\_All5Systems\_PerSite\_pKhalf\_Protocols1\_and\_2.csv}).

\begin{table}[htbp]
  \centering
  \renewcommand{\thetable}{S4a}
  \caption{Protocol 1 (Pure-Coupling $\Delta\mathrm{pH}$ Slice) Per-Site $\mathrm{p}K_{1/2}$ and Signed ($\Delta\mathrm{p}K_{1/2}$)}
  \label{tab:s4a}
  \tiny
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{llrrrrr}
    \toprule
    System (Sites) & Model & Site 0 ($\Delta$) & Site 1 ($\Delta$) & Site 2 ($\Delta$) & Site 3 ($\Delta$) & Max $|\Delta|$ \\
    \midrule
    drkN-015* (D8,E31,E40,E45) & Full 16-macro ref & $-$0.1726 & $-$0.1853 & $-$0.7877 & $-$0.7115 & 0.0000 \\
    drkN-015* (D8,E31,E40,E45) & Frozen 13 + 5 proxies & $-$0.1804 ($-$0.0078) & $-$0.1837 (+0.0017) & $-$0.7792 (+0.0085) & $-$0.7092 (+0.0023) & 0.0085 \\
    drkN-001 (D8,E31,E40,E45) & Full 81-state ref & $-$0.1367 & $-$0.2493 & $-$0.8857 & $-$1.3119 & 0.0000 \\
    drkN-001 (D8,E31,E40,E45) & Frozen 29 + 3 proxies & $-$0.1456 ($-$0.0089) & $-$0.2464 (+0.0029) & $-$0.8768 (+0.0089) & $-$1.3121 ($-$0.0002) & 0.0089 \\
    drkN-001 (D8,E31,E40,E45) & Same block, no proxies & 0.0000 (+0.1367) & $-$0.1850 (+0.0643) & $-$0.7521 (+0.1336) & $-$1.1891 (+0.1228) & 0.1367 \\
    drkN-001 (D8,E31,E40,E45) & 9 single + 6 proxies & $-$0.1614 ($-$0.0248) & $-$0.2601 ($-$0.0108) & $-$0.4765 (+0.4093) & $-$0.5786 (+0.7333) & 0.7333 \\
    drkN-001 (D8,E31,E40,E45) & 9 single independent & 0.0000 (+0.1367) & 0.0000 (+0.2493) & 0.0000 (+0.8857) & 0.0000 (+1.3119) & 1.3119 \\
    drkN-001 (D8,E31,E40,E45) & 33 all-pairwise & $-$0.1340 (+0.0027) & $-$0.2457 (+0.0037) & $-$0.8861 ($-$0.0004) & $-$1.2734 (+0.0385) & 0.0385 \\
    drkN-010 (D8,E31,E40,E45) & Full 81-state ref & $-$0.1398 & $-$0.1488 & $-$1.3590 & $-$1.0273 & 0.0000 \\
    drkN-010 (D8,E31,E40,E45) & Frozen 13 + 5 proxies & $-$0.1564 ($-$0.0167) & $-$0.1679 ($-$0.0192) & $-$1.2492 (+0.1098) & $-$1.1641 ($-$0.1368) & 0.1368 \\
    drkN-010 (D8,E31,E40,E45) & Same block, no proxies & 0.0000 (+0.1398) & 0.0000 (+0.1488) & $-$0.9213 (+0.4377) & $-$0.9213 (+0.1061) & 0.4377 \\
    drkN-010 (D8,E31,E40,E45) & 9 single + 6 proxies & $-$0.1745 ($-$0.0347) & $-$0.1885 ($-$0.0398) & $-$0.4959 (+0.8631) & $-$0.4804 (+0.5470) & 0.8631 \\
    drkN-010 (D8,E31,E40,E45) & 9 single independent & 0.0000 (+0.1398) & 0.0000 (+0.1488) & 0.0000 (+1.3590) & 0.0000 (+1.0273) & 1.3590 \\
    drkN-010 (D8,E31,E40,E45) & 33 all-pairwise & $-$0.1435 ($-$0.0037) & $-$0.1524 ($-$0.0037) & $-$1.3356 (+0.0234) & $-$1.0411 ($-$0.0137) & 0.0234 \\
    1PGA (E15,E19,D36,E42) & Full 81-state ref & $-$0.2837 & $-$0.2201 & $-$0.2496 & $-$0.2064 & 0.0000 \\
    1PGA (E15,E19,D36,E42) & Frozen 13 + 5 proxies & $-$0.2729 (+0.0108) & $-$0.2343 ($-$0.0142) & $-$0.2418 (+0.0078) & $-$0.2083 ($-$0.0019) & 0.0142 \\
    1PGA (E15,E19,D36,E42) & Same block, no proxies & $-$0.0987 (+0.1851) & $-$0.0987 (+0.1214) & 0.0000 (+0.2496) & 0.0000 (+0.2064) & 0.2496 \\
    1PGA (E15,E19,D36,E42) & 9 single + 6 proxies & $-$0.2684 (+0.0153) & $-$0.2303 ($-$0.0102) & $-$0.2425 (+0.0071) & $-$0.2089 ($-$0.0025) & 0.0153 \\
    1PGA (E15,E19,D36,E42) & 9 single independent & 0.0000 (+0.2837) & 0.0000 (+0.2201) & 0.0000 (+0.2496) & 0.0000 (+0.2064) & 0.2837 \\
    1PGA (E15,E19,D36,E42) & 33 all-pairwise & $-$0.2903 ($-$0.0066) & $-$0.2309 ($-$0.0108) & $-$0.2496 (+0.0000) & $-$0.2067 ($-$0.0003) & 0.0108 \\
    1UBQ (E16,E18,D39,E51) & Full 81-state ref & $-$0.3891 & $-$0.4676 & $-$0.2056 & $-$0.2475 & 0.0000 \\
    1UBQ (E16,E18,D39,E51) & Frozen 17 + 4 proxies & $-$0.4016 ($-$0.0125) & $-$0.4291 (+0.0385) & $-$0.2103 ($-$0.0047) & $-$0.2270 (+0.0205) & 0.0385 \\
    1UBQ (E16,E18,D39,E51) & Same block, no proxies & $-$0.2638 (+0.1252) & $-$0.2638 (+0.2037) & $-$0.1081 (+0.0974) & $-$0.1081 (+0.1394) & 0.2037 \\
    1UBQ (E16,E18,D39,E51) & 9 single + 6 proxies & $-$0.3086 (+0.0804) & $-$0.3295 (+0.1380) & $-$0.2171 ($-$0.0115) & $-$0.2353 (+0.0122) & 0.1380 \\
    1UBQ (E16,E18,D39,E51) & 9 single independent & 0.0000 (+0.3891) & 0.0000 (+0.4676) & 0.0000 (+0.2056) & 0.0000 (+0.2475) & 0.4676 \\
    1UBQ (E16,E18,D39,E51) & 33 all-pairwise & $-$0.3652 (+0.0239) & $-$0.4653 (+0.0023) & $-$0.1961 (+0.0094) & $-$0.2383 (+0.0092) & 0.0239 \\
    \bottomrule
  \end{tabular}}
\end{table}

\begin{table}[htbp]
  \centering
  \renewcommand{\thetable}{S4b}
  \caption{Protocol 2 (Type-Anchored Nominal pH: Asp $=3.8$, Glu $=4.2$) Per-Site $\mathrm{p}K_{1/2}$ and Signed ($\Delta\mathrm{p}K_{1/2}$)}
  \label{tab:s4b}
  \tiny
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{llrrrrr}
    \toprule
    System (Sites) & Model & Site 0 ($\Delta$) & Site 1 ($\Delta$) & Site 2 ($\Delta$) & Site 3 ($\Delta$) & Max $|\Delta|$ \\
    \midrule
    drkN-015* (D8,E31,E40,E45) & Full 16-macro ref & 3.6551 & 8.0801 & 2.3739 & 0.4980 & 0.0000 \\
    drkN-015* (D8,E31,E40,E45) & Frozen 13 + 5 proxies & 3.6588 (+0.0037) & 8.0801 (+0.0000) & 2.3555 ($-$0.0184) & 0.5244 (+0.0264) & 0.0264 \\
    drkN-001 (D8,E31,E40,E45) & Full 81-state ref & 3.5575 & 5.0820 & 5.0847 & 0.2689 & 0.0000 \\
    drkN-001 (D8,E31,E40,E45) & Frozen 29 + 3 proxies & 3.5506 ($-$0.0069) & 5.0820 ($-$0.0000) & 5.0846 ($-$0.0002) & 0.2817 (+0.0128) & 0.0128 \\
    drkN-001 (D8,E31,E40,E45) & Same block, no proxies & 3.8000 (+0.2425) & 5.0862 (+0.0042) & 5.0901 (+0.0054) & 0.4216 (+0.1527) & 0.2425 \\
    drkN-001 (D8,E31,E40,E45) & 9 single + 6 proxies & 3.5496 ($-$0.0080) & 5.0899 (+0.0079) & 5.0926 (+0.0079) & 1.2240 (+0.9551) & 0.9551 \\
    drkN-001 (D8,E31,E40,E45) & 9 single independent & 3.8000 (+0.2425) & 5.1948 (+0.1128) & 5.1981 (+0.1133) & 2.2072 (+1.9382) & 1.9382 \\
    drkN-001 (D8,E31,E40,E45) & 33 all-pairwise & 3.5635 (+0.0060) & 5.0821 (+0.0001) & 5.0848 (+0.0001) & 0.3010 (+0.0321) & 0.0321 \\
    drkN-010 (D8,E31,E40,E45) & Full 81-state ref & 3.6216 & 5.4661 & 0.8605 & 3.9125 & 0.0000 \\
    drkN-010 (D8,E31,E40,E45) & Frozen 13 + 5 proxies & 3.5941 ($-$0.0274) & 5.4650 ($-$0.0010) & 0.8696 (+0.0091) & 3.8749 ($-$0.0376) & 0.0376 \\
    drkN-010 (D8,E31,E40,E45) & Same block, no proxies & 3.8000 (+0.1784) & 5.4737 (+0.0076) & 1.1932 (+0.3327) & 4.0906 (+0.1781) & 0.3327 \\
    drkN-010 (D8,E31,E40,E45) & 9 single + 6 proxies & 3.5888 ($-$0.0327) & 5.4650 ($-$0.0010) & 2.1422 (+1.2817) & 3.8856 ($-$0.0269) & 1.2817 \\
    drkN-010 (D8,E31,E40,E45) & 9 single independent & 3.8000 (+0.1784) & 5.4737 (+0.0076) & 3.0022 (+2.1417) & 4.1241 (+0.2116) & 2.1417 \\
    drkN-010 (D8,E31,E40,E45) & 33 all-pairwise & 3.6124 ($-$0.0091) & 5.4661 ($-$0.0000) & 0.8783 (+0.0178) & 3.9079 ($-$0.0045) & 0.0178 \\
    1PGA (E15,E19,D36,E42) & Full 81-state ref & $-$0.0687 & 5.4039 & 3.5002 & 6.5869 & 0.0000 \\
    1PGA (E15,E19,D36,E42) & Frozen 13 + 5 proxies & $-$0.0332 (+0.0356) & 5.4045 (+0.0006) & 3.4850 ($-$0.0152) & 6.5870 (+0.0000) & 0.0356 \\
    1PGA (E15,E19,D36,E42) & Same block, no proxies & 0.2942 (+0.3629) & 5.5134 (+0.1095) & 3.8000 (+0.2998) & 6.5951 (+0.0081) & 0.3629 \\
    1PGA (E15,E19,D36,E42) & 9 single + 6 proxies & $-$0.0260 (+0.0427) & 5.4045 (+0.0006) & 3.4850 ($-$0.0152) & 6.5870 (+0.0000) & 0.0427 \\
    1PGA (E15,E19,D36,E42) & 9 single independent & 0.4916 (+0.5603) & 5.5134 (+0.1095) & 3.8000 (+0.2998) & 6.5951 (+0.0081) & 0.5603 \\
    1PGA (E15,E19,D36,E42) & 33 all-pairwise & $-$0.0586 (+0.0101) & 5.4038 ($-$0.0001) & 3.4917 ($-$0.0085) & 6.5869 (+0.0000) & 0.0101 \\
    1UBQ (E16,E18,D39,E51) & Full 81-state ref & 2.2031 & 5.2977 & 3.5124 & 4.0822 & 0.0000 \\
    1UBQ (E16,E18,D39,E51) & Frozen 17 + 4 proxies & 2.2202 (+0.0171) & 5.2997 (+0.0020) & 3.5074 ($-$0.0050) & 4.1145 (+0.0323) & 0.0323 \\
    1UBQ (E16,E18,D39,E51) & Same block, no proxies & 2.4558 (+0.2527) & 5.3143 (+0.0166) & 3.6303 (+0.1179) & 4.2557 (+0.1734) & 0.2527 \\
    1UBQ (E16,E18,D39,E51) & 9 single + 6 proxies & 2.3925 (+0.1894) & 5.3000 (+0.0023) & 3.5058 ($-$0.0066) & 4.1139 (+0.0316) & 0.1894 \\
    1UBQ (E16,E18,D39,E51) & 9 single independent & 2.9820 (+0.7789) & 5.3157 (+0.0180) & 3.8000 (+0.2876) & 4.3023 (+0.2200) & 0.7789 \\
    1UBQ (E16,E18,D39,E51) & 33 all-pairwise & 2.2530 (+0.0499) & 5.2977 (+0.0000) & 3.5151 (+0.0027) & 4.0828 (+0.0006) & 0.0499 \\
    \bottomrule
  \end{tabular}}
\end{table}

\section{Adversarial 33-State Residual Decomposition and 81-Bit Corner Witness}
Writing $r_{\mathrm{frozen}}=r_{33}+r_{\mathrm{cross}}$ on the common 48 3H/4H states gives $\|r_{\mathrm{frozen}}\|_2^2=\|r_{33}\|_2^2+\|r_{\mathrm{cross}}\|_2^2+2\langle r_{33},r_{\mathrm{cross}}\rangle$. Center-point sums of squared errors ($\text{kJ}^2/\text{mol}^2$): in 1UBQ, $\mathrm{SSE}_{17}=1.2369$, $\mathrm{SSE}_{33}=2.7252$, $\mathrm{SSE}_{\mathrm{cross}}=1.3408$, cross term $-2.8291$ (cosine $-0.7400$); in 1PGA, $\mathrm{SSE}_{13}=0.4848$, $\mathrm{SSE}_{33}=0.6721$, $\mathrm{SSE}_{\mathrm{cross}}=0.9995$, cross term $-1.1867$ (cosine $-0.7240$). Feasible shared-box corner counterexamples confirm 33-state all-pairwise beats the sparse model in both proteins ($0.1357$ vs $0.3164\,\text{kJ/mol}$ in 1UBQ, $\Delta\mathrm{SSE}=-3.873$; $0.0860$ vs $0.2936\,\text{kJ/mol}$ in 1PGA at the exact 81-bit corner indexed in base-3 order $i=0,\dots,80$ with \texttt{0}$=L_i$ and \texttt{1}$=U_i$: \texttt{011111111010101001110100000\allowbreak 111100100100000000100100000\allowbreak 000000001110000111100100100}, $\Delta\mathrm{MAE}=-0.2076\,\text{kJ/mol}$, exact $\Delta\mathrm{SSE}<0$).

\section{Complete 1UBQ (7-Model) and 1PGA (11-Model) Ablation Tables and Frozen Data SHA-256 Manifest}
\begin{table}[htbp]
  \centering
  \renewcommand{\thetable}{S5a}
  \caption{1UBQ 7-Model Shared-Box Ablation (Conservative Per-State $\Delta\mathrm{MAE}$ LB/UB)}
  \label{tab:s5a}
  \scriptsize
  \begin{tabular}{lrrrr}
    \toprule
    1UBQ Model & Retained & Ctr MAE & Shared-Box $\Delta\mathrm{MAE}$ LB / UB & Ctr TV LB \\
    \midrule
    17\_frozen\_blocks\_plus\_proxy (ref) & 17 & 0.1329 & 0.0000 / 0.0000 & 0.0288 \\
    9\_independent & 9 & 4.5221 & $+3.9131$ / $+4.7122$ & 0.4535 \\
    17\_frozen\_blocks\_no\_cross\_proxy & 17 & 1.8706 & $+1.3996$ / $+1.8179$ & 0.1917 \\
    9\_all\_geometry\_proxies & 9 & 0.6725 & $+0.1432$ / $+0.8614$ & 0.1237 \\
    17\_alternative\_02\_13\_plus\_proxy & 17 & 0.6471 & $+0.1571$ / $+0.8178$ & 0.1189 \\
    17\_alternative\_03\_12\_plus\_proxy & 17 & 0.7452 & $+0.2209$ / $+0.9059$ & 0.1237 \\
    33\_full\_pairwise (adversarial) & 33 & 0.1943 & $-0.3718$ / $+0.7045$ & 0.0439 \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \renewcommand{\thetable}{S5b}
  \caption{1PGA 11-Model Shared-Box Ablation (Conservative Per-State $\Delta\mathrm{MAE}$ LB/UB vs 960 HiGHS LPs)}
  \label{tab:s5b}
  \scriptsize
  \begin{tabular}{lrrrr}
    \toprule
    1PGA Model & Retained & Ctr MAE & Shared-Box $\Delta\mathrm{MAE}$ LB / UB & Ctr TV LB \\
    \midrule
    13\_orig\_plus\_5proxy (ref) & 13 & 0.0842 & 0.0000 / 0.0000 & 0.0267 \\
    9\_indep & 9 & 3.3523 & $+2.6807$ / $+3.5279$ & 0.3227 \\
    13\_orig\_no\_proxy & 13 & 2.6912 & $+2.0420$ / $+2.6941$ & 0.2940 \\
    9\_plus\_6proxy & 9 & 0.0791 & $-0.2120$ / $+0.2092$ & 0.0285 \\
    13\_alt\_E15\_D36 & 13 & 0.0670 & $-0.2878$ / $+0.2564$ & 0.0229 \\
    13\_alt\_D36\_E42 & 13 & 0.0685 & $-0.3263$ / $+0.3060$ & 0.0303 \\
    13\_alt\_E19\_D36 & 13 & 0.0751 & $-0.2993$ / $+0.2722$ & 0.0293 \\
    17\_two\_pair\_E15E19\_D36E42 & 17 & 0.0769 & $-0.1563$ / $+0.1473$ & 0.0287 \\
    13\_alt\_E15\_E42 & 13 & 0.0808 & $-0.2637$ / $+0.2551$ & 0.0265 \\
    13\_alt\_E19\_E42 & 13 & 0.0847 & $-0.2434$ / $+0.2284$ & 0.0299 \\
    33\_all\_pairwise (adversarial) & 33 & 0.0962 & $-0.3944$ / $+0.7505$ & 0.0283 \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \renewcommand{\thetable}{S6}
  \caption{SHA-256 Manifest of Six Bundled Frozen Reference CSV Tables (Exact Byte Counts)}
  \label{tab:s6}
  \tiny
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{llrl}
    \toprule
    System & Bundled Filename & Bytes & SHA-256 Digest \\
    \midrule
    drkN-015 (16m) & \texttt{b992\_macro\_\_macro\_comparison.csv} & 1,034 & \texttt{f2ef3b465bbfe761e3cdde8d0ccc349612a4d09bc94bf8739b2e0d40e530fd03} \\
    drkN-001 (81$\mu$) & \texttt{b1007\_cand29\_\_B1007\_candidate29.csv} & 12,170 & \texttt{27f0ccd1a13b889351d447b9261ce7a0e702dd69822893501ff1948d7e3472b8} \\
    drkN-010 (paired) & \texttt{b1032\_cand13\_\_B1027\_candidate13.csv} & 10,999 & \texttt{ad7cd3ac7c70446281eca77437a013ee5ada34ff7433f4200b6261ab7484d00a} \\
    drkN-010 (hist.) & \texttt{b1027\_cand13\_\_B1027\_candidate13.csv} & 9,963 & \texttt{87c4943325d79435a05c3ff42b13c766dc821fb537df2a1f6d5b4a4d586aaa74} \\
    1PGA (81$\mu$) & \texttt{b1063\_all81\_\_B1063\_all81\_free\_energies.csv} & 12,551 & \texttt{cb65502ff8879b73f2523a5e3a0fffe3668ec3c41934e3615c7e769cb71540d0} \\
    1UBQ (81$\mu$) & \texttt{b1084\_all81\_\_B1084\_81\_states.csv} & 15,417 & \texttt{73ce7faaa6e2dc5243bb41035bd4c715273c6f756b1d5a130aecbab825e216f9} \\
    \bottomrule
  \end{tabular}}
\end{table}

\noindent\textbf{Reproducibility Scope Note.} The six bundled CSV tables, prepared geometry-proxy JSON files, per-site $\mathrm{p}K_{1/2}$ CSV, and 1D curve CSV directly reproduce all center-energy $\mathrm{MAE}/\mathrm{RMSE}/\max|r|$ metrics, all five-system Protocol 1 and 2 1D curves and two-way $\mathrm{p}K_{1/2}$ roots, and all four manuscript figures. Re-running full shared-box polar/Bernstein all-activity certificates, 95-digit event witnesses, or raw triplicate importance-sampling replay additionally relies on the full archived per-state replicate-endpoint and certificate bundles.

\clearpage
\endgroup